\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,shapes.geometric}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    bookmarksnumbered=true,
    pdflang=en,
    pdftitle={Moufang geometry VI: Associators and quantum spheres},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\definecolor{plane}{RGB}{30,94,149}
\definecolor{capset}{RGB}{178,63,61}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}
\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Moufang geometry\\VI: Associators and quantum spheres}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We use the associator of a Moufang loop to put signs in the half-commutation relations of a quantum sphere. For the octonions we obtain $7$ half-liberated sections and $7$ twisted ones. Restoring the unit allows quantum translations to exchange the $2$ types. We determine the matrix points, quantum isometries and character moments for symmetric signs positive on repetitions. For binary alternating forms of a given order at least $3$ the topology of the real locus recovers the form. For trilinear forms through dimension $8$ the Betti numbers suffice.
\end{abstract}

\begin{figure}[!b]
\footnotesize
\raggedright
\rule{.28\textwidth}{.4pt}\par
\vspace{2pt}
\end{figure}

\begingroup
\color{linkred}
\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\setlength{\parskip}{1.7pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Take $3$ of the $7$ imaginary basis units of the octonions. In $7$ of the $35$ cases the units associate. In the other $28$, moving the brackets changes the sign. Label the units by $I=\mathbb F_2^3-\{0\}$. The triples that associate are the Fano lines~\cite{Baez}
$$L=\{a,b,a+b\},\qquad a,b\in I,\quad a\ne b$$
and we denote their family by $\mathcal L$.

Use this sign to reverse $3$ coordinates. We obtain the sphere $X_{\det}$ given by
$$x_a=x_a^*,\qquad \sum_{a\in I}x_a^2=1,\qquad x_a x_b x_c=(-1)^{\det(a,b,c)}x_c x_b x_a$$
where the determinant is taken over $\mathbb F_2$. How many coordinates can be nonzero if the $x_a$ are real numbers? What changes if they form an irreducible family of matrices?

We use $[S]$ for the section obtained by setting $x_a=0$ outside $S$. On the half-liberated sphere~\cite{BG} all reversal signs are positive. On its twist~\cite{B} the sign is negative exactly for distinct labels.

\begin{samepage}
\begin{theoremA} The octonionic sphere decomposes as
$$X_{\det}=\bigcup_{L\in\mathcal L}S_{\mathbb R,*}^2[L]\ \cup\ \bigcup_{L\in\mathcal L}\bar S_{\mathbb R,*}^3[I-L]$$
with a half-liberated sphere on each line and a twisted one on each complement. Its real locus and possible irreducible matrix sizes are
$$X_{\det}(\mathbb R)=\bigcup_{L\in\mathcal L} S^2[L],\qquad \{\dim\pi:\pi\ {\rm irreducible}\}=\{1,2,4\}$$
where $\pi$ ranges over the irreducible representations of $C(X_{\det})$.
\end{theoremA}
\end{samepage}

On a line we can use all $3$ real coordinates. On its complement we can use at most $2$. With matrices we can use all $4$ by taking the identity and the $3$ Pauli matrices, each divided by $2$.

The $7$ units, their negatives and $\pm1$ form a Moufang loop. Recall that a loop has a unit and bijective left and right translations. It is Moufang if
$$(xy)(zx)=(x(yz))x$$
for all $x,y,z$. By Moufang's theorem~\cite{M}, any $3$ elements that associate generate a group. In our example the $3$ units on a line generate a quaternion group. Any other triple of distinct units from $I$ generates the whole loop.

For any finite Moufang loop with a proper central subgroup, label the coordinates by the nonidentity cosets. Give a triple the sign $+1$ if its representatives associate and $-1$ otherwise. Centrality makes the choice of representatives immaterial and Moufang's theorem makes the sign symmetric. The coordinate algebra itself is an associative $C^*$-algebra.

For the code loops of Griess~\cite{Griess} we replace the determinant by an alternating trilinear form $A$ on a binary space $V$. Write $X_A$ for the resulting sphere. Which sets $S$ occur as the support, the set of indices $a$ with $x_a\ne0$?

\begin{samepage}
\begin{theoremB} Let $A$ be alternating trilinear on a finite binary space $V$. Fix $\emptyset\ne S\subset V-\{0\}$, choose $p\in S$ and put $W=\operatorname{span}\{a+p:a\in S\}$. For $X_A$ we have
$$\begin{aligned}
S\text{ supports a real point}&\quad\Longleftrightarrow\quad A|_{(\operatorname{span}S)^3}=0\\
S\text{ supports an irreducible matrix point}&\quad\Longleftrightarrow\quad A|_{W^3}=0
\end{aligned}$$
where $S$ denotes the exact support. In the matrix case the minimum size is
$$m_{\min}(S)=2^h,\qquad 2h=\operatorname{rank}\big(A(p,\cdot,\cdot)|_{W\times W}\big)$$
independently of the choice of $p$.
\end{theoremB}
\end{samepage}

Thus for matrices we first translate $S$ so that one of its points becomes the origin. For a sum of $d$ octonion blocks the largest supports have sizes $4^d-1$ for scalars and $4^d$ for irreducible matrices. Some of the latter require size $2^d$. We describe all cases of equality.

Can we recover $A$ from the real points alone? Suppose we forget the labels and keep only the position of the real locus in the ordinary sphere, up to an orthogonal transformation.

\begin{samepage}
\begin{theoremC} Let $A,A'$ be binary alternating trilinear forms on $V=\mathbb F_2^n$ and set $N=2^n-1$. Then
$$QX_A(\mathbb R)=X_{A'}(\mathbb R)\ \text{ for some } Q\in O_N\quad\Longleftrightarrow\quad A=\sigma^*A'\ \text{ for some }\sigma\in GL(V)$$
and each such $Q$ gives an orthogonal isomorphism of the noncommutative spheres.
\end{theoremC}
\end{samepage}

Which quantum symmetries act linearly on the coordinates? We denote the universal orthogonal compact quantum group acting in this way by $G^+(X_A)$. Write $\Gamma_N^*$ for the group on $N$ involutions with relations $abc=cba$ on generators. The radical consists of the $a$ with $A(a,b,c)=0$ for all $b,c$.

\begin{samepage}
\begin{theoremD} Let $A$ have zero radical on $V=\mathbb F_2^n$, with $n\geq 3$, and set $N=2^n-1$. The affine quantum isometry group is
$$G^+(X_A)=\widehat{\Gamma_N^*}\rtimes \operatorname{Stab}_{GL(V)}(A)$$
where the stabilizer permutes the generators. For the octonions the permutation group is $GL(3,2)$, of order $168$.
\end{theoremD}
\end{samepage}

For a nonzero radical we allow orthogonal blocks. Here the same calculation with $4$ letters controls supports and symmetries. Reversing the first $3$ letters and the last $3$ in either order gives the same permutation. If the signs disagree, the product vanishes. Taking a partial trace recovers the original sign because the label $0$ is absent.

What if we keep the unit of the octonions as an eighth coordinate? All $14$ maximal sections have dimension $3$. Their labels are the affine planes in $\mathbb F_2^3$, with the $7$ planes through $0$ giving the positive sign and the other $7$ giving the twist. A translation can exchange these types, using $2$ by $2$ Pauli matrices. The resulting permutation group on the labels grows from $GL(3,2)$ to
$$AGL(3,2)=\mathbb F_2^3\rtimes GL(3,2),\qquad \#AGL(3,2)=1344$$
and acts transitively on the planes. We determine the affine quantum isometries for arbitrary symmetric signs positive on repetitions. The character moments come from independent Haar unitary matrices, reducing for these octonion examples to random walks in the plane.

Suppose now that we forget even the embedding of the real locus. In the octonion example the intersections of the $7$ ordinary spheres tell us which Fano lines pass through a common point. Can we recognize the spheres from the topology of their union?

For an alternating $k$-linear form $A$ on a finite binary space $V$, let $X(A)$ consist of the real unit vectors indexed by $V-\{0\}$ whose support spans a space on which $A$ vanishes. Thus $X(A)=X_A(\mathbb R)$ for $k=3$. We can even take a product with a manifold.

\begin{samepage}
\begin{theoremE} Let $A,A'$ be nonzero binary alternating forms of orders $k,k'\ge3$. For nonempty connected Hausdorff second countable manifolds $M,M'$ without boundary we have
$$X(A)\times M\simeq X(A')\times M'\quad\Longrightarrow\quad k=k',\quad\dim M=\dim M',\quad A=\sigma^*A'$$
where $\simeq$ denotes homeomorphism and $\sigma$ is a binary linear isomorphism between the underlying spaces. For fixed $k$ and known manifold dimension we can also allow the zero form.
\end{theoremE}
\end{samepage}

For a trilinear form we may take $M$ to be a point. The characters of the abstract $C^*$-algebra then give the space we need. We also ask how much of $A$ we can recover from sums of signs on planar diagrams. Prism sums have a geometric interpretation, but inequivalent forms can have the same prism sums.

How much survives up to homotopy? The real locus is a wedge of suspensions indexed by isotropic subspaces. For the octonions it has the homotopy type
$$\bigvee_7 S^2\ \vee\ \bigvee_{22} S^1$$
with $14$ circles from the points of the Fano plane and $8$ from its incidence graph. For a trilinear form in dimension $n\le8$ the Betti numbers over any field determine the form. At $n=8$ just the degrees $14,30,126$ suffice.

The paper is organized as follows. Sections 1-4 introduce the signs and determine the supports of matrix points, first for the octonions and then for several blocks. Sections 5 and 6 deal with the embedded real locus, isometries and characters. Section 7 treats polynomial relations and growth. Sections 8 and 9 relate the planar sums to incidences of coordinate sections. Sections 10 and 11 treat reconstruction with a manifold factor and the homotopy type of the real locus. Section 12 describes the computational checks.

\medskip
\noindent{\em Acknowledgements.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Moufang loops and half-liberation}

For an associative algebra the $2$ words $(ab)c$ and $a(bc)$ agree by definition. To retain information about a failure of associativity in an associative algebra, we need $2$ words which can still be different. Half-liberation supplies such a pair, namely $abc$ and $cba$. The relation between these words arises in the orthogonal quantum groups of \cite{BS,BV}. For its consequences in the Hopf algebra setting see Bichon and Dubois-Violette~\cite{BDV}.

Recall that a loop is a set with a unit in which left and right multiplication by any element are bijections. A loop is Moufang if it satisfies
$$(ab)(ca)=(a(bc))a$$
for all $a,b,c$. We use Moufang's theorem \cite{M}, which says that if $(ab)c=a(bc)$, the subloop generated by $a,b,c$ is a group. In particular any $2$ elements generate a group, by taking $c=1$. The center consists of the elements commuting with everything and associating in every position with every pair.

\begin{samepage}
\begin{defn} Let $L$ be a finite Moufang loop, $C$ a subgroup of its center with $C\ne L$, and $I=(L/C)-\{C\}$. For $a,b,c\in I$ put
$$
\varepsilon(a,b,c)=
 \begin{cases}
  +1 & \text{if }(\tilde a\tilde b)\tilde c=\tilde a(\tilde b\tilde c),\\
-1 & \text{otherwise}\end{cases}
$$
where the tildes denote arbitrary lifts to $L$. The Moufang sphere $S_{L,C}$ is the closed quantum subspace of the real free sphere with universal coordinate algebra generated by
$$x_a=x_a^*,\qquad \sum_{a\in I}x_a^2=1,\qquad x_a x_b x_c=\varepsilon(a,b,c)x_c x_b x_a$$
for all $a,b,c\in I$.
\end{defn}
\end{samepage}

Changing the $3$ lifts multiplies both bracketings by the same central element. The sign is symmetric by Moufang's theorem and is positive on repetitions, since we can choose equal lifts. The test takes place upstairs. Indeed, our main example has an abelian quotient. The universal algebra exists since the generators are contractions and each coordinate axis supplies a scalar representation.

If $L$ is a group we obtain the half-liberated sphere of \cite{BG}. Conversely, a failure of associativity in $L$ necessarily involves $3$ distinct nonidentity cosets. Its $3$ coordinates cannot all be nonzero at a real point. This already distinguishes the resulting sphere from the full half-liberated one.

There is another use of the name in the literature. Bertram \cite{Be} studies quadratic level sets with ternary operations giving loop structures after a base point is chosen. Here the loop is finite and supplies the indices and signs of the equations.

We give an example where the associator need not be a central sign. For a finite group $G$ take Chein's loop $M(G,2)=G\sqcup Gu$ \cite{Ch,V}. Besides the given product on $G$, the rules are
$$g(hu)=(hg)u,\qquad (gu)h=(gh^{-1})u,\qquad (gu)(hu)=h^{-1}g$$
We take $C=\{1\}$, so that $u$ is one of the coordinates.

\begin{samepage}
\begin{prop} For $g,h\in G-\{1\}$ the Chein sphere satisfies
$$
x_g x_h x_u=
 \begin{cases}
 x_u x_h x_g & gh=hg,\\
-x_u x_h x_g & gh\ne hg\end{cases}
$$
In particular the real points on the $3$-coordinate sections through $u$ determine which pairs of elements of $G$ commute.
\end{prop}
\end{samepage}

\begin{proof} The Chein product gives the bracketings
$$(gh)u,\qquad g(hu)=(hg)u$$
which agree exactly when $g$ and $h$ commute. For distinct $g,h$ the point with all $3$ coordinates equal to $1/\sqrt3$ and all the others zero is allowed exactly in this case.
\end{proof}

We next specialize to binary signs. Write $V=\mathbb F_2^n$, $n\geq1$, and use addition for its group operation. An alternating trilinear form $A$ vanishes on repetitions and is symmetric in characteristic $2$. Put $I=V-\{0\}$ and write $X_A$ for the sphere with signs $(-1)^{A(a,b,c)}$. All these spheres come from loops. In Hsu's description~\cite{Hsu}, the associator is obtained by polarizing a cubic form. We give the construction in coordinates following O'Brien and Vojt\v echovsk\'y~\cite{OV}.

\begin{samepage}
\begin{prop} Every binary alternating trilinear form $A$ is realized by a central extension of $V$ by $\mathbb F_2$, with product and associator given by
$$(s,a)(t,b)=(s+t+f(a,b),a+b),\qquad \delta f=A$$
where $\delta f$ is the sign exponent for a change of brackets. Replacing $f$ by $f+B$ for any bilinear $B$ leaves $X_A$ unchanged.
\end{prop}
\end{samepage}

\begin{proof} For basis vectors $e_i$ write $A_{ijk}=A(e_i,e_j,e_k)$ and set
$$f(a,b)=\sum_{i<j<k} A_{ijk} (a_i a_j b_k+a_i a_k b_j+a_j a_k b_i)$$
For this product on $\mathbb F_2\times V$ division is unique, the unit is $(0,0)$ and the first factor is central. On comparing brackets we get
$$\delta f(a,b,c)=f(a,b)+f(a+b,c)+f(b,c)+f(a,b+c)=A(a,b,c)$$
since each summand gives the $6$ terms of the corresponding determinant. To pass from $(xy)(zx)$ to $(x(yz))x$ the $2$ bracket changes cost $A(a+b,c,a)+A(a,b,c)=0$, for grades $a,b,c$. This proves the Moufang identity. A bilinear summand has zero coboundary.
\end{proof}

On a fixed set of grades the square of a lift and its commutation relations with other lifts can change while every coordinate relation stays the same.

\section{Supports and matrix points}

The useful property of the sign so far is purely combinatorial. In this section let $I$ be any finite nonempty set and let $\varepsilon$ be any symmetric sign on $I^3$ which is $+1$ on repetitions. Write $X_\varepsilon$ for the sphere with this sign. A matrix point of size $m$ is a unital $*$-homomorphism from $C(X_\varepsilon)$ to $M_m(\mathbb C)$. Its support is the set of indices for which the image of $x_i$ is nonzero. The distinction between arbitrary and irreducible points matters because direct sums can enlarge supports.

Write $\varepsilon_{ijk}=\varepsilon(i,j,k)$ and put
$$q(i,j,k,l)= \varepsilon_{ijk}\varepsilon_{ijl}\varepsilon_{ikl}\varepsilon_{jkl}$$
Thus $q=1$ on repetitions. Call $S\subset I$ admissible if $q=1$ on $S^4$. In the terminology of Seidel \cite{S}, the negative triples on an admissible set form a two-graph. Indeed, each set of $4$ points contains an even number of negative triples.

\begin{samepage}
\begin{lem}\label{four} The squares $x_i^2$ are central. Moreover,
$$x_i x_j x_k x_l=0$$
whenever $q(i,j,k,l)=-1$.
\end{lem}
\end{samepage}

\begin{proof} The relation for $i,i,j$ gives centrality. Starting with $ijkl$ the $2$ sequences of reversals are
$$ijkl\to kjil\to klij,\qquad ijkl\to ilkj\to klij$$
The $2$ signs are $\varepsilon_{ijk}\varepsilon_{ijl}$ and $\varepsilon_{jkl}\varepsilon_{ikl}$. If these signs differ the word must vanish.
\end{proof}

For the Chein loop of the symmetric group $S_3$, take its $3$ transpositions $a,b,c$. They associate, while each pair fails to commute. The $4$ signs on $a,b,c,u$ are $+,-,-,-$, so that $x_a x_b x_c x_u=0$. We now show that the $4$-letter obstruction gives the complete answer for supports.

In any irreducible representation, Schur's lemma gives
$$x_i^2=r_i^2\,1,\qquad r_i\ge0,\qquad\sum_i r_i^2=1$$
since the squares are central. The fiber at $r$ means the quotient by these square relations. Its support is $S=\{i:r_i>0\}$. Every $x_i$ on $S$ becomes invertible, while $x_i=0$ off $S$ by the $C^*$-identity.

\begin{samepage}
\begin{thm}\label{fibre} The fiber at $r$ is nonzero exactly when $S$ is admissible. In this case choose $p\in S$, set $J=S-\{p\}$ and write $(-1)^{B_{ij}}=\varepsilon_{ipj}$ for $i,j\in J$. The fiber is
$$\mathcal T_B\rtimes\mathbb Z_2,\qquad \mathcal T_B=C^*\big(u_i\text{ unitary},\ u_i u_j=(-1)^{B_{ij}}u_j u_i\big)$$
where the generator of $\mathbb Z_2$ sends each $u_i$ to $u_i^*$.
\end{thm}
\end{samepage}

\begin{proof} Necessity follows from Lemma~\ref{four} and invertibility. Write $s_i=x_i/r_i$ on $S$. These are self-adjoint unitaries. Putting $t=s_p$ and $u_i=s_i t$, with $u_p=1$, gives
$$t^2=1,\qquad t u_i t=u_i^*,\qquad u_i u_j=\varepsilon_{ipj}u_j u_i$$
The last formula follows by reversing $s_i s_p s_j$. Conversely the relations on the $u_i$ are preserved by replacing every generator by its adjoint, so this prescription gives an automorphism of order dividing $2$. The algebra $\mathcal T_B$ is nonzero. For example, on a tensor product of copies of $\mathbb C^2$ indexed by $J$ in a fixed order, put
$$u_i=X_i\prod_{j<i}Z_j^{B_{ij}},\qquad X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}$$
where subscripts specify the tensor factors. These involutions also allow $t=1$.

In the crossed product set $s_i=u_i t$. Then
$$s_i s_j s_k=u_i u_j^*u_k t =\varepsilon_{ipj}\varepsilon_{ipk}\varepsilon_{jpk} u_k u_j^*u_i t=\varepsilon_{ijk}s_k s_j s_i$$
The last equality is $q(i,j,k,p)=1$. Thus $x_i=r_i s_i$ on $S$, extended by zero, gives the inverse construction.
\end{proof}

The binary rank of $B$ is independent of the chosen $p$. In fact $B$ specifies a bilinear form on the even weight subspace of $\mathbb F_2^S$ in the basis $e_i+e_p$, $i\ne p$. Passing to $e_i+e_q=(e_i+e_p)+(e_q+e_p)$ gives the prescription with $q$ as base point by the same $4$-sign identity. Denote the rank by $2h$.

\begin{samepage}
\begin{thm}\label{sizes} For an admissible support $S$ and any radii $r$ strictly positive on $S$ and zero elsewhere, we have
$$\{\dim\pi:\pi\text{ irreducible at }r\}=\begin{cases}
\{1\}&\#S=1\\
\{2^h,2^{h+1}\}&\#S\ge2
\end{cases}$$
where $2h=\operatorname{rank} B$. In particular every irreducible representation is finite dimensional.
\end{thm}
\end{samepage}

\begin{proof} In the crossed product each $u_i^2+u_i^{-2}$ is central. In an irreducible representation it is a scalar $\lambda_i$, so
$$u_i^4-\lambda_i u_i^2+1=0$$
and we can reduce each exponent to the range $0,\ldots,3$. Ordering the generators and moving $t$ to the right shows that the image is finite dimensional.

Choose an irreducible summand $E$ for the unitaries $u_i$. On $E$ their squares are scalar. Multiplying by phases makes them involutions with commutation matrix $B$. To change binary basis take the corresponding ordered products of the involutions, multiplying a product by $\mathrm i$ if its square is $-1$. The new generators have the transformed commutation matrix and generate the same algebra, since the change of basis is invertible.

A symplectic basis modulo the radical now gives $h$ anticommuting pairs, commuting across pairs, and central signs. Each pair generates $M_2(\mathbb C)$, as one sees with $X,Z$ above. The central signs act as scalars. Thus the image on $E$ is $M_{2^h}(\mathbb C)$. This argument also constructs involutions $\Gamma_i$ of size $2^h$ with the prescribed signs generating the whole matrix algebra, by reversing the change of basis.

The space $tE$ is another irreducible summand for the $u_i$. It either equals $E$ or has zero intersection with it. Since $E+tE$ is invariant under all generators we get the stated bound. For the smaller size use $u_i=\Gamma_i$ and $t=1$. For the larger size put
$$
u_i=\begin{pmatrix}z_i\Gamma_i&0\\0&\bar z_i\Gamma_i\end{pmatrix},
 \qquad t=\begin{pmatrix}0&1\\1&0\end{pmatrix}
$$
in block notation, with $z_i\in\mathbb T$. Choose one $z_i^2$ outside $\mathbb R$. Its $2$ eigenvalues in $u_i^2$ distinguish the blocks, each of which is irreducible for the $u_i$. The flip $t$ interchanges them, giving irreducibility. With $J$ empty only the involution $t$ remains.
\end{proof}

The same matrix model applies at the boundary, where some radii vanish. For $S\subset I$ write $X_\varepsilon[S]$ for the coordinate section obtained by setting $x_i=0$ outside $S$. A union of closed quantum subspaces means that the intersection of the kernels of the restriction maps is zero.

\begin{samepage}
\begin{prop}\label{faithful} On an admissible section $S$ fix the above matrices with $\Gamma_p=1$. The formulas
$$
x_i\to
 \begin{pmatrix}0&z_i\\ \bar z_i&0\end{pmatrix}\otimes\Gamma_i,
 \qquad \sum_{i\in S}|z_i|^2=1
$$
give a faithful family on $X_\varepsilon[S]$. The whole sphere is the union of its sections on maximal admissible sets.
\end{prop}
\end{samepage}

\begin{proof} The commutation signs of the $\Gamma_i$ give the required triple relations. For a fixed fiber with support $S$ put $z_p=r_p$ and $z_i=r_i w_i$ for $i\ne p$. The first diagonal block on the torus of Theorem~\ref{fibre} is $u_i\to w_i\Gamma_i$. This model is faithful as the phases $w_i$ vary independently. Indeed the kernel is invariant under $u_i\to v_i u_i$ for $v\in\mathbb T^J$. Writing $\alpha_v(u_i)=v_i u_i$ and $u^k$ for an ordered monomial, we have
$$\int_{\mathbb T^J}\alpha_v(u^k)\,dv=\mathbf 1_{k=0}\,1$$
for normalized Haar measure, so the fixed algebra consists of the scalars. Averaging a positive element is faithful by continuity, so the kernel is zero. In the doubled model the diagonal and off-diagonal blocks distinguish the $2$ coefficients of $a+bt$, proving faithfulness on the crossed product as well.

At a smaller support $S'$ choose $q\in S'$ as pivot. The first block now uses $\Gamma_i\Gamma_q$ in place of $\Gamma_i$. These unitaries have commutation signs $\varepsilon_{iqj}$ and the same phase argument applies. Every irreducible representation factors through a fiber, and every admissible support lies in a maximal one. This proves both assertions.
\end{proof}

For the constant positive sign this gives the usual model of the half-liberated sphere over the complex sphere, studied by Bichon \cite{Bi}. The matrices $\Gamma_i$ record the extra information needed to pass from the positive sign to a two-graph.

\section{The octonions and the Fano plane}

The distinction between brackets and order is important for the octonions. We recall the binary description of the product, as in Albuquerque and Majid \cite{AM}. For $u=(u_1,u_2)$ put $h_u=\mathrm i^{u_1}\mathrm j^{u_2}$ in the quaternions. Then
$$h_u h_v=(-1)^{g(u,v)}h_{u+v},\qquad g(u,v)=u_1v_1+u_2v_1+u_2v_2$$
The conjugate of $h_u$ is $(-1)^{Q(u)}h_u$, with $Q(u)=g(u,u)$. Let $B(u,v)=g(u,v)+g(v,u)$.

\begin{samepage}
\begin{prop} In the signed octonion loop $O_{16}=\{\pm e_a:a\in\mathbb F_2^3\}$, with $e_0=1$, the rule is
$$(e_a e_b)e_c=(-1)^{\det(a,b,c)}e_a(e_b e_c)$$
in a suitable orthonormal basis. Thus $S_{O_{16},\{\pm1\}}=X_{\det}$.
\end{prop}
\end{samepage}

\begin{proof} Use the Cayley-Dickson product $(p,q)(r,s)=(pr-\bar s q,sp+q\bar r)$ and put $e_{(u,0)}=(h_u,0)$, $e_{(u,1)}=(0,h_u)$. For $a=(u,\alpha)$, $b=(v,\beta)$ the $4$ products give $e_a e_b=(-1)^{f(a,b)}e_{a+b}$ with
$$f(a,b)=g(u,v)+\beta B(u,v)+\alpha Q(v)+\alpha\beta$$
For $c=(w,\gamma)$ the $2$ bilinear terms disappear from $\delta f$. The remaining terms give $\gamma B(u,v)+\beta B(u,w)+\alpha B(v,w)$, which is the determinant. This gives the Moufang identity by Proposition~1.3.
\end{proof}

For $3$ distinct imaginary units one always has $(e_a e_b)e_c=-(e_c e_b)e_a$. Indeed the $3$ pairwise exchanges cost $3$ minus signs, and the $2$ changes of brackets have the same sign and cancel. Thus the usual reversal of the units with fixed brackets would give the twisted rule everywhere. Our construction takes the sign from a change of brackets and uses it in a reversal of coordinates.

To describe the geometry, for any alternating $A$ put
$$\Delta_A(a,b,c,d)=A(b+a,c+a,d+a)$$
Expanding gives the sum of the $4$ values of $A$ on triples. In particular $\Delta_A$ is symmetric. We say that a subspace $W$ is isotropic for $A$ when $A|_{W^3}=0$.

\begin{samepage}
\begin{thm}\label{support} Fix $\emptyset\ne S\subset V-\{0\}$, $p\in S$ and $W=\operatorname{span}_{\mathbb F_2}\{a+p:a\in S\}$. The support tests for $X_A$ are
$$\begin{aligned}
S\text{ is a scalar support}&\quad\Longleftrightarrow\quad A|_{(\operatorname{span} S)^3}=0\\
S\text{ is an irreducible support}&\quad\Longleftrightarrow\quad A|_{W^3}=0
\end{aligned}$$
and the least matrix size in the second case is
$$m_{\min}(S)=2^h,\qquad 2h=\operatorname{rank}\big(A(p,\cdot,\cdot)|_{W\times W}\big)$$
for any choice of the base point $p$.
\end{thm}
\end{samepage}

\begin{proof} Here $q(a,b,c,d)=(-1)^{\Delta_A(a,b,c,d)}$. Fixing the first label to be $p$ shows that admissibility forces $A$ to vanish on triples of generators of $W$. Conversely all differences of elements of $S$ belong to $W$, so isotropy suffices. The entries of $B$ in Theorem~\ref{fibre} are
$$B_{ab}=A(a,p,b)=A(p,a+p,b+p)$$
so $B$ is the pullback of $A(p,\cdot,\cdot)|_{W\times W}$ under the surjection $e_a\to a+p$ for $a\in S-\{p\}$. Pullback by a surjection preserves rank, giving the assertion by Theorem~\ref{sizes}. For scalars every triple on the support must have positive sign, a condition equivalent by trilinearity to isotropy of the linear span.
\end{proof}

In dimension $3$ the maximal isotropic subspaces for the determinant are the planes. A plane through $0$ has $3$ nonzero points. Its other coset has $4$, and any $3$ of these are linearly independent.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \shift/\side in {0/0,7/1}{
 \begin{scope}[xshift=\shift cm]
 \coordinate (1) at (0,2.4);
 \coordinate (2) at (-2.07846,-1.2);
 \coordinate (4) at (2.07846,-1.2);
 \coordinate (3) at (-1.03923,0.6);
 \coordinate (5) at (1.03923,0.6);
 \coordinate (6) at (0,-1.2);
 \coordinate (7) at (0,0);
 \draw[gray!65,line width=.7pt] (1)--(2)--(4)--cycle (1)--(6) (2)--(5) (4)--(3) (7) circle (1.2);
 \ifnum\side=0
   \draw[plane,line width=1.5pt] (7) circle (1.2);
 \fi
 \foreach \k in {1,2,4,7}{
   \ifnum\side=1
     \node[circle,fill=capset,text=white,inner sep=0pt,minimum size=16pt] at (\k) {$\k$};
   \else
     \node[circle,fill=white,draw=gray!70,inner sep=0pt,minimum size=16pt] at (\k) {$\k$};
   \fi}
 \foreach \k in {3,5,6}{
   \ifnum\side=0
     \node[circle,fill=plane,text=white,inner sep=0pt,minimum size=16pt] at (\k) {$\k$};
   \else
     \node[circle,fill=white,draw=gray!70,inner sep=0pt,minimum size=16pt] at (\k) {$\k$};
   \fi}
 \end{scope}}
 \node[plane] at (0,-1.95) {Line $\{3,5,6\}\qquad S_{\mathbb R,*}^2$};
 \node[capset] at (7,-1.95) {Complement $\{1,2,4,7\}\qquad\bar S_{\mathbb R,*}^3$};
\end{tikzpicture}
\end{center}

We use the binary expansions of $1,\ldots,7$, with $1,2,4$ the basis vectors. The circle is the seventh line, since $3+5=6$ in binary vector addition. The same picture works for each choice of line.

\begin{samepage}
\begin{thm}\label{fano} Writing $\mathcal L$ for the Fano lines and $I=\mathbb F_2^3-\{0\}$, we have the coordinate decomposition
$$X_{\det}= \bigcup_{L\in\mathcal L} S_{\mathbb R,*}^{2}[L] \ \cup\ \bigcup_{L\in\mathcal L}\bar S_{\mathbb R,*}^{3}[I-L]$$
The real locus is the union of the $7$ classical $2$-spheres on the lines. Each $2$ meet in the antipodal pair corresponding to their common Fano point.
\end{thm}
\end{samepage}

\begin{proof} Every admissible set lies in an affine plane by Theorem~\ref{support}, and every such plane with $0$ deleted when necessary is admissible. Every linear plane $P$ in $\mathbb F_2^3$ yields the $2$ supports
$$L=P-\{0\},\qquad I-L=p+P\quad(p\notin P)$$
of sizes $3$ and $4$ respectively. A line cannot lie in a complement since $2$ Fano lines meet. The $14$ sets are therefore maximal. Their signs give precisely the $2$ types of spheres displayed, by Proposition~\ref{faithful}. The scalar description follows from the linear span criterion.
\end{proof}

The distinction already appears for supports of size $3$. Counting supports, with no multiplicity for the points on one support, gives the following table.
\begin{center}
\begin{tabular}{|l|rrrr|}\hline
Size of the support & $1$ & $2$ & $3$ & $4$\\
\hline Real points & $7$ & $21$ & $7$ & $0$\\ Irreducible matrix points & $7$ & $21$ & $35$ & $7$\\ \hline
\end{tabular}
\end{center}

On a complement choose the pivot first. The $3$ remaining generators of the torus anticommute in pairs, so their binary matrix has rank $2$. At equal radii an irreducible point of least size is
$$
(x_1,x_2,x_4,x_7)=\frac12
 \left(1,\
 \begin{pmatrix}0&1\\1&0\end{pmatrix},\
 \begin{pmatrix}0&-\mathrm i\\\mathrm i&0\end{pmatrix},\
 \begin{pmatrix}1&0\\0&-1\end{pmatrix}\right)
$$
on the complement in the picture. Theorem~\ref{sizes} also gives size $4$. On a line the corresponding rank is zero and the possible sizes are $1,2$. Thus the full list of irreducible sizes on the octonionic sphere is $1,2,4$.

The finite support enumeration is reproduced in \texttt{checks.py} via \texttt{check.py}.

\medskip
\noindent\textit{The space of radii.} Let us go back to an arbitrary symmetric sign on a finite set $I$, with $+1$ on repetitions. In an irreducible representation the squares $x_i^2$ are scalars $r_i^2$. Denote by $K_\varepsilon$ the simplicial complex of admissible sets, and by $|K_\varepsilon|$ its realization inside the simplex on $I$, consisting of the points with admissible support.

\begin{samepage}
\begin{thm}\label{vi:radii} The squares generate a central subalgebra of $C(X_\varepsilon)$, given by
$$C^*(x_i^2:i\in I)=C(|K_\varepsilon|)$$
with the barycentric coordinates corresponding to the elements $x_i^2$. This space is simply connected when $\#I\ge3$. For the octonions it is homotopy equivalent to a wedge of $13$ spheres $S^2$.
\end{thm}
\end{samepage}

\begin{proof} The squares are central by Lemma~\ref{four}, with sum $1$. By Theorem~\ref{fibre} the possible joint values $(r_i^2)$ in the irreducible representations are precisely the points of $|K_\varepsilon|$. This gives the first assertion. All the sets with at most $3$ elements are admissible, so $K_\varepsilon$ contains the $2$-skeleton of the simplex. The $2$-skeleton is simply connected, and adding faces of higher dimension does not change this.

For the octonions we have the $2$-skeleton of the simplex with $7$ vertices, which is a wedge of $\binom63=20$ spheres $S^2$, and we add the $7$ tetrahedra on the complements of the lines. Each triangle is contained in at most one of these tetrahedra, since $2$ complements have $2$ common points. Collapse each tetrahedron along one free triangle. We are left with a complex of dimension $2$ which is simply connected, with reduced Euler characteristic $20-7=13$. Represent a basis of $H_2$ by spheres using Hurewicz. The resulting homology equivalence from their wedge is a homotopy equivalence by simple connectivity.
\end{proof}

The faces on $4$ vertices recover $q$ from the labeled complex. The sign itself need not be determined, since the half-liberated sphere and its twist both give the full simplex. The program \texttt{radii.py} enumerates the admissible faces for the octonions.

\section{Several octonion blocks}

Take $d$ copies of the octonions and multiply elementary tensors factor by factor. The signs multiply as well. This gives
$$V=U^d,\qquad U=\mathbb F_2^3,\qquad A_d(a,b,c)=\sum_{j=1}^d\det(a_j,b_j,c_j)$$
Here each $a_j$ is a vector in $U$. The sphere has $8^d-1$ coordinates, one for each nonzero grade of the tensor product. We must allow for cancellations between blocks. For instance the diagonal $\{(x,x):x\in U\}$ is isotropic for $A_2$, although its $2$ projections are all of $U$. For the largest subspaces this phenomenon disappears.

\begin{samepage}
\begin{thm}\label{large} Every isotropic subspace $W$ for $A_d$ satisfies $\dim W\le 2d$, with
$$\dim W=2d\quad\Longleftrightarrow\quad W=P_1\times\ldots\times P_d,\qquad \dim P_j=2$$
where the $P_j$ are linear planes in $U$.
\end{thm}
\end{samepage}

\begin{proof} Choose $x\in W$ with as many nonzero blocks as possible, say $t$. Reorder the factors so these come first. Projection on the first $t$ blocks is injective on $W$, since adding a nonzero vector in the kernel to $x$ would increase $t$. In $U^t$ the form
$$(y,z)\to\sum_{j=1}^t\det(x_j,y_j,z_j)$$
has rank $2t$ and radical $\prod_{j=1}^t\mathbb F_2 x_j$ of dimension $t$. The projected space is isotropic for this bilinear form. Its image modulo the radical has dimension at most $t$, and therefore $\dim W\leq 2t\leq 2d$.

If $\dim W=2d$ then $t=d$ and $W$ must contain the entire radical just described. In particular it contains the vector supported in the $j$-th block with value $x_j$. Testing against this vector gives $\det(x_j,y_j,z_j)=0$ for all $y,z\in W$. Thus for the block projections $\pi_j$ we have
$$\dim \pi_j W\le2,\qquad 2d=\dim W\le\sum_j\dim\pi_jW\le2d$$
since $x_j\ne0$ in every block. Equality of total dimensions forces every projection to be a plane and $W$ to be their product. The converse follows by taking determinants.
\end{proof}

Each plane in $U$ has exactly one translate avoiding $0$. The cost of translating a factor can now be read off independently in each block.

\begin{samepage}
\begin{cor}\label{extreme} In $X_{A_d}$ the largest real supports have size $4^d-1$ and there are $7^d$ of them. The largest irreducible supports have size $4^d$, with distribution
$$\#\{S:\#S=4^d,\ m_{\min}(S)=2^\ell\}=7^d\binom{d}{\ell}$$
for each $1\le\ell\le d$, counting irreducible supports $S$.
\end{cor}
\end{samepage}

\begin{proof} In the linear case we delete zero from a product of planes. In the affine case equality requires a whole translate $p+W$ of a product of planes with $0\notin p+W$. Both bounds follow from Theorems~\ref{support} and \ref{large}. On a factor $P_j$ the form $\det(p_j,\cdot,\cdot)$ is zero if $p_j\in P_j$ and nonsingular otherwise. The rank on $W$ is therefore
$$\operatorname{rank} A_d(p,\cdot,\cdot)|_{W\times W}=2\#\{j:p_j\notin P_j\}=2\ell$$
where $\ell$ counts the translated factors. Choosing the planes and then the translated positions gives the count. The direction space of a full affine support recovers the planes, so there is no overcounting.
\end{proof}

For $d=2$ the sphere has $63$ coordinates. Its $49$ largest real supports have size $15$. Among the $147$ supports of size $16$, there are $98$ requiring size $2$ and $49$ requiring size $4$. One can see the minimal models directly. Use one scalar per label on a linear plane, including its zero, and the $4$ Pauli choices from Section 3 on each translated plane. Tensor the chosen matrices across the factors and divide each product by $2^d$.

A bilinear change of the exponent of multiplication leaves every one of these statements unchanged. For example, with $f$ the one-block octonion exponent, let $G$ be any simple graph on the $d$ blocks and $\lambda$ a fixed linear functional on $U$. The exponents
$$
f_G(a,b)=\sum_j f(a_j,b_j)+
 \sum_{\substack{i<j\\ij\in E(G)}}\lambda(a_i)\lambda(b_j)
$$
all have coboundary $A_d$. Indeed, the first sum contributes one determinant per block, and the second is bilinear, with zero coboundary by Proposition~1.3. The entire graph family in fixed dimension gives one and the same labeled sphere. Any reconstruction using this sphere alone must therefore stop at the associator.

\section{Recovering the form from real points}

Suppose that we know the set of real points in its ambient Euclidean space, but have lost the binary labels and even the coordinate axes. A first step is to look for great spheres of every dimension in that set. We need the maximal ones under inclusion, which can have different dimensions.

Write $R=\{a:A(a,V,V)=0\}$ for the radical, $\bar V=V/R$ and $\bar A$ for the induced form. Group the labels into the nonempty sets
$$I_\alpha=\{a\in V-\{0\}:a+R=\alpha\},\qquad \alpha\in\bar V$$
Let $H_\alpha$ be their real coordinate spans. If $R=0$ the zero block is absent. Otherwise it has size $\#R-1$ and each other block has size $\#R$.

\begin{samepage}
\begin{lem}\label{blocks} The real locus of $X_A$ with its Euclidean embedding determines the unordered family
$$\{H_\alpha:I_\alpha\ne\emptyset\},\qquad H_\alpha=\operatorname{span}_{\mathbb R}\{e_a:a\in I_\alpha\}$$
even when all coordinate labels have been erased.
\end{lem}
\end{samepage}

\begin{proof} The cone on the real locus is the finite union of coordinate spaces
$$E_W=\operatorname{span}_{\mathbb R}\{e_a:a\in W-\{0\}\}$$
where $W$ runs over maximal isotropic linear subspaces of $V$. These are exactly the maximal real linear subspaces in the cone. Indeed a real vector space is never a finite union of proper linear subspaces, as one sees by multiplying linear equations vanishing on the respective subspaces.

The orthogonal projections onto the $E_W$ commute. Their simultaneous eigenspaces group together precisely the labels belonging to the same maximal isotropic subspaces. Every $W$ contains $R$, since adjoining $R$ preserves isotropy. Thus $2$ labels in one coset have identical membership.

Conversely, if $a+b\notin R$, there are $y,z$ with $A(a,y,z)\ne A(b,y,z)$. Interchange $a,b$ so the first value is $0$. Then $\operatorname{span}_{\mathbb F_2}(a,y,z)$ is isotropic, and any maximal isotropic extension contains $a$ and excludes $b$. This separates the labels and proves the assertion.
\end{proof}

In particular the real locus distinguishes the axes up to signs when $R=0$. To recover the labels we need just one elementary observation. A bijection $\sigma$ of $2$ binary spaces preserving a trilinear form of zero radical is linear. Indeed, testing
$$\sigma(a+b)+\sigma(a)+\sigma(b)$$
against every pair $\sigma(c),\sigma(d)$ gives zero by trilinearity. The same reasoning applies to a bijection of punctured spaces once we extend it by $\sigma(0)=0$.

\begin{samepage}
\begin{thm}\label{congruence} Let $A,A'$ be binary alternating trilinear forms on $V$. Write $X_A(\mathbb R)$ for the real locus and $\simeq_O$ for congruence by a real orthogonal change of coordinates. We have
$$A=\sigma^*A'\ \text{ for some }\sigma\in GL(V)\quad\Longleftrightarrow\quad X_A\simeq_O X_{A'}\quad\Longleftrightarrow\quad X_A(\mathbb R)\simeq_O X_{A'}(\mathbb R)$$
and each congruence of the real loci works for the spheres. The group of these congruences for $A$ is
$$\left(\prod_{\alpha:I_\alpha\ne\emptyset} O(H_\alpha)\right) \rtimes \operatorname{Stab}_{GL(\bar V)}(\bar A)$$
after fixing an ordering of the labels in each block.
\end{thm}
\end{samepage}

\begin{proof} A linear equivalence permutes the coordinates and carries the signs with it. Passing to scalar points gives the next implication.

By Lemma~\ref{blocks}, a congruence permutes the blocks preserving their dimensions. Their number and sizes determine $\#R$, and the zero block, if present, is distinguished by size. The test for $3$ blocks is
$$\bar A(\alpha,\beta,\gamma)=0\quad\Longleftrightarrow\quad H_\alpha+H_\beta+H_\gamma\subseteq E_W\ \text{ for some maximal isotropic }W$$
using the maximal real spaces in the cone. Indeed lifts of the $3$ quotient labels then associate, and conversely a zero triple spans an isotropic space, which we can enlarge to contain $R$ and then extend to a maximal one. The same test applies to repeated blocks. Consequently the permutation, extended by zero if necessary, preserves all values of the quotient form. The preceding observation makes it linear.

Choose complements of the radicals. The quotient isomorphism lifts on these complements, and any linear isomorphism of the radicals completes it to an equivalence of the forms. Finally, within blocks the signs are constant for fixed input blocks, so trilinearity of the coordinate relations allows arbitrary real orthogonal changes inside the blocks. They preserve the sum of squares as well. This proves the assertion about the individual congruences and the group formula, including $A=0$ with one block.
\end{proof}

The proof uses the real points as an embedded set. With only the abstract $C^*$-algebra, the span of the coordinates is no longer part of the given data.

\begin{samepage}
\begin{question}\label{abstractform} Does the implication
$$C(X_A)\simeq C(X_{A'})\quad\Longrightarrow\quad A=\sigma^*A'\ \text{ for some binary linear isomorphism }\sigma$$
hold for an arbitrary unital $C^*$-isomorphism?
\end{question}
\end{samepage}

An abstract isomorphism still gives a homeomorphism of the character spaces. In the embedded problem the linear structure gives a second way to enlarge the class of maps, by allowing operator coefficients.

\section{Quantum isometries}

Goswami~\cite{Go} defines quantum isometries using a spectral triple. Here the given embedding of the sphere singles out the linear span of its coordinates, and we ask for symmetries preserving this span.

An orthogonal change of coordinates can have coefficients in a unital $C^*$-algebra $D$. We take $1_D\ne0$, require all entries of $u=(u_{ia})$ to be self-adjoint and impose $u^t u=uu^t=1$. For $2$ forms $A,A'$ in the same dimension consider the substitution
$$x_a\to y_a=\sum_i u_{ia}\otimes x'_i \quad\text{in } D\otimes C(X_{A'})$$
Here $a$ labels the source and $i$ the target. For $A=A'$ the universal such change defines the affine quantum isometry group, in the compact matrix quantum group formalism of Woronowicz \cite{Wo}. We give the relations explicitly. Our column convention amounts to using a right action after flipping the $2$ tensor factors.

On the third tensor power of the coordinate space put
$$T_A(e_a\otimes e_b\otimes e_c) =(-1)^{A(a,b,c)}e_c\otimes e_b\otimes e_a$$
This is a self-adjoint involution. Write $U_k$ for the matrix whose $(i_1\ldots i_k,a_1\ldots a_k)$ entry is $u_{i_1a_1}\ldots u_{i_ka_k}$, in the indicated order.

\begin{samepage}
\begin{lem}\label{cubic} The substitution defines a $*$-homomorphism if and only if
$$T_{A'}U_3=U_3 T_A$$
In particular the one-sided requirement that the $y_a$ satisfy the source relations suffices for this equality.
\end{lem}
\end{samepage}

\begin{proof} We first determine the kernel of the scalar map $m_A(e_a\otimes e_b\otimes e_c)=x_a x_b x_c$. It contains the range of $P_A=(1-T_A)/2$. For the reverse inclusion restrict to any set of at most $3$ labels. It is admissible, so we can use the model of Proposition~\ref{faithful}. The upper right block of a cubic word is
$$z_a\bar z_b z_c\,\Gamma_a\Gamma_b\Gamma_c$$
Distinct monomials in $z,\bar z$ of total degree $3$ are linearly independent on the complex unit sphere. Homogeneity extends any identity to the whole space, where the claim follows by changing variables to real and imaginary parts. The scalar monomial determines the middle index and the unordered pair of outer indices. The matrix coefficient is invertible, and the $2$ orders differ by the prescribed sign. Testing every such set gives $\ker m_A=\operatorname{range}(P_A)$.

Orthogonality already gives $\sum_a y_a^2=1$. The cubic relations say that $U_3$ sends the range of $P_A$ into the range of $P_{A'}$, by the kernel calculation with coefficients in $D$. The matrix $U_3$ is unitary, being an ordered product of $3$ copies of $u$ on the $3$ legs. Its entrywise adjoint is also unitary, since it is obtained by reversing both index strings. Hence
$$U_3P_A U_3^*\leq P_{A'},\qquad Tr(U_3 P_A U_3^*)=Tr(P_A)\,1_D$$
Here $Tr$ sums diagonal entries only. The second identity follows by expanding the sum and using unitarity of the entrywise adjoint, without cyclically permuting coefficients. Both scalar projections have rank $(N^3-N^2)/2$, since $Tr(T_A)=N^2$ for $N=2^n-1$. A positive matrix whose diagonal sum is zero vanishes. We obtain equality of the projections and hence the intertwining relation. The converse follows from the same kernel calculation.
\end{proof}

There are $2$ things to recover from $T_A$, the reversal itself and the equivalence relation modulo the radical. Both can be obtained by tracing out legs. Put $M=2^n$, so that $N=M-1$, and take unnormalized partial traces.

\begin{samepage}
\begin{lem}\label{trace} Let $T_1=T_A\otimes1$, $T_2=1\otimes T_A$ and $F_A=(T_1T_2)^2$. The operator $F_A$ is diagonal with entries $(-1)^{\Delta_A(a,b,c,d)}$. Its partial trace on the last leg is diagonal with entries
$$R_A(a,b,c)=M\,{\bf1}_{A(a+b,a+c,\cdot)=0}-(-1)^{A(a,b,c)}$$
If $n\geq2$, the spectral projection for the value $1$ selects exactly the triples with $A(a,b,c)=1$. Tracing out one more leg gives an operator whose top eigenspace is spanned by the $e_a\otimes e_b$ with $a+b\in \operatorname{rad}\,A$.
\end{lem}
\end{samepage}

\begin{proof} The permutations in $T_1,T_2$ commute. The product of the $4$ signs is the one in Lemma~\ref{four}, giving the first formula. Summing over all $d\in V$ gives $M$ or zero according as the linear functional $A(a+b,a+c,\cdot)$ is zero or nonzero. We remove the term $d=0$, which is $(-1)^{A(a,b,c)}$. When the functional is zero, its value at $a$ shows that $A(a,b,c)=0$. Thus the possible values are $N,-1,1$, with the last one detecting precisely the negative sign.

The next partial trace is a sum of $N^2$ signs. It attains $N^2$ precisely when
$$A(a+b,c+a,d+a)=0$$
for every $c,d\ne0$. As $V-\{a\}$ spans $V$ for $n\geq2$, this is equivalent to $a+b\in \operatorname{rad}\,A$.
\end{proof}

Tensoring an intertwiner with an identity, composing intertwiners and taking right partial traces all preserve the intertwining equation. For the trace, attach $\sum_i e_i\otimes e_i$ on the right, apply the operator tensored with the identity, and contract the last $2$ legs. Orthogonality gives both the insertion and contraction formulas. Spectral projections here are polynomials, using the union of the $2$ finite spectra. Thus the same operations apply between $A$ and $A'$.

In particular the diagonal sign intertwines, and multiplying it by $T_A$ recovers ordinary reversal. Writing these identities and the last projection of Lemma~\ref{trace} in entries gives
$$
\begin{aligned}
 u_{ia}u_{jb}u_{kc}&=u_{kc}u_{jb}u_{ia},\\
 u_{ia}u_{jb}u_{kc}&=0 &&\text{if }A'(i,j,k)\ne A(a,b,c),\\
u_{ia}u_{jb}&=0 &&\text{if exactly one of }i+j\in \operatorname{rad}\,A',
                  \ a+b\in \operatorname{rad}\,A\text{ holds}\end{aligned}
$$
For $n=1$ all $3$ statements are immediate. For the octonions the first partial trace is $7,-1,1$ on repetitions, lines and bases, respectively. The second is $17\,1+32P$, where $P(e_a\otimes e_b)=\delta_{ab}e_a\otimes e_b$. Indeed for $a\ne b$ there are $2$ repetitions, one completing point on the line and $4$ remaining choices, giving $14-1+4=17$.

\begin{samepage}
\begin{thm}\label{quantum} An orthogonal substitution with operator entries from $X_A$ to $X_{A'}$ exists precisely when $A$ and $A'$ are linearly equivalent. For $A=A'$ the universal algebra is a direct sum over $\sigma\in \operatorname{Stab}_{GL(\bar V)}(\bar A)$. On the summand $\sigma$ the entries satisfy
$$u_{ia}=0\quad(i\in I_\alpha,\ a\in I_\beta,\ \alpha\ne\sigma(\beta)),\qquad u_{ia}u_{jb}u_{kc}=u_{kc}u_{jb}u_{ia}$$
and the blocks on $I_{\sigma(\beta)}\times I_\beta$ are arbitrary orthogonal matrices subject only to this global half-commutation.
\end{thm}
\end{samepage}

\begin{proof} Work in the $C^*$-algebra generated by the entries of $u$. Write $\alpha,\beta$ for target and source blocks. By half-commutation all $u_{ia}^2$ are central. For fixed $a\in I_\beta$ put
$$p_{\alpha a}=\sum_{i\in I'_\alpha}u_{ia}^2$$
For fixed $a$ these elements sum to $1$, and their products for different $\alpha$ vanish by the last displayed zero relation. They are therefore central projections. If $b$ belongs to the same source block as $a$, then $p_{\alpha a}p_{\gamma b}=0$ for $\alpha\ne\gamma$, so that $p_{\alpha a}=p_{\alpha b}$. Write $p_{\alpha\beta}$ for their common value.

The row sums of squares give projections $q_{\alpha\beta}$ by the same argument with rows and columns interchanged. Both projections act as the identity on every entry in the indicated block. Summing over that block in the $2$ orders gives
$$(\#I_\beta)p_{\alpha\beta} =\sum_{i\in I'_\alpha,\,a\in I_\beta}u_{ia}^2 =(\#I'_\alpha)q_{\alpha\beta}$$
It follows that the projections agree and that a nonzero block must be square. Thus the projections give a permutation of the blocks on each nonzero common central summand. In particular the block sizes match, and the zero block is fixed whenever present.

For such a permutation, mismatched signs on $3$ blocks would force every corresponding triple product to vanish. Fix $3$ source columns, multiply each product by its adjoint and sum over the $3$ target rows in the prescribed blocks. On this summand the successive column norms give
$$\sum_{i,j,k}(u_{ia}u_{jb}u_{kc})(u_{ia}u_{jb}u_{kc})^*=1$$
for the fixed columns $a,b,c$, contradicting vanishing of every term. Thus the permutation preserves the quotient form and is linear by the argument of Section 5. Consequently $A$ and $A'$ are equivalent.

Conversely, an equivalence gives a scalar substitution. In the case $A=A'$, on each indicated permutation any family of orthogonal blocks with global half-commutation intertwines $T_A$ by direct substitution. Scalar permutation matrices show that every summand occurs. The central projections are recovered from the entries as above, so there are no additional relations.
\end{proof}

For the universal algebra with $A=A'$ the coproduct is $\Delta(u_{ia})=\sum_j u_{ij}\otimes u_{ja}$. It respects the relations by composition. The matrix and its entrywise adjoint are unitary and the entries generate, giving a compact matrix quantum group. At $A=0$ there is just one orthogonal block with half-commuting entries, recovering $O_N^*$.

\begin{samepage}
\begin{cor}\label{zero} For zero radical set $H=\operatorname{Stab}_{GL(V)}(A)$. Then
$$G^+(X_A)=\widehat{\Gamma_N^*}\rtimes H,\qquad \Gamma_N^*\simeq\mathbb Z^{N-1}\rtimes_{-1}\mathbb Z_2$$
where $H$ acts by permuting the $N$ involutions of the presentation.
\end{cor}
\end{samepage}

\begin{proof} All blocks are singletons. Write $p_\sigma$ for the central summand projections, $p_{ia}=\sum_{\sigma(a)=i}p_\sigma$, and $s_i=\sum_a u_{ia}$. Then $u_{ia}=s_i p_{ia}$. The $s_i$ are half-commuting involutions with no further relations, and the algebra is $C^*(\Gamma_N^*)\otimes C(H)$. The formulas
$$\Delta(p_\sigma)=\sum_{\pi\rho=\sigma}p_\pi\otimes p_\rho, \qquad \Delta(s_i)=\sum_{\pi\in H}s_i p_\pi\otimes s_{\pi^{-1}(i)}$$
give the stated semidirect product. Choosing one generator $s_p$, the $s_i s_p$ for $i\ne p$ commute and are inverted by $s_p$. Conversely in the displayed discrete semidirect product, multiplying the free abelian generators by the inverting involution gives the required half-commuting involutions, together with the involution itself. The constructions are inverse.
\end{proof}

The program \texttt{paper\_checks.py} tests the partial traces. For the determinant, $H=GL(3,2)$ since every invertible binary matrix has determinant $1$. Its order is $7\cdot6\cdot4=168$. For several blocks we can still read off the finite group.

\begin{samepage}
\begin{prop} For $A_d$ the radical is zero and
$$\operatorname{Stab}(A_d)=GL(3,2)^d\rtimes S_d$$
in its natural action on the $8^d-1$ nonzero grades.
\end{prop}
\end{samepage}

\begin{proof} Each nonzero block contributes rank $2$, so
$$\operatorname{rank}A_d(x,\cdot,\cdot)=2\#\{j:x_j\ne0\}$$
and a stabilizer preserves the vectors supported on a single block. $2$ distinct such vectors belong to the same block exactly when their sum still has one nonzero block. This recovers the block permutation. Every invertible change in one block preserves the determinant, which proves the converse.
\end{proof}

\medskip
\noindent\textit{Arbitrary signs.} The partial trace used the omission of $0$. What happens for a general sign, in particular when the unit is kept as a label? We go back to a finite set $I$ with $N\ge2$ elements and a symmetric sign $\varepsilon$ which is $+1$ on repetitions, with the product $q$ of $4$ signs from Section 2. This function is the coboundary of $\varepsilon$, see Cameron~\cite{Ca}, and so it satisfies
$$q(j,k,l,m)\,q(i,k,l,m)\,q(i,j,l,m)\,q(i,j,k,m)\,q(i,j,k,l)=1$$
by cancellation. We call $i,j$ twins when $q(i,j,k,l)=1$ for all $k,l$. The formula says that twins can replace one another in $q$, and the converse follows by repetition. Thus we have an equivalence relation. For $X_A$ with $n\ge2$ the twins are the pairs with $i+j\in{\rm rad}\,A$.

For sets of the same size, use the signed reversal $T_\varepsilon$ given by $e_i\otimes e_j\otimes e_k\to\varepsilon(i,j,k)\,e_k\otimes e_j\otimes e_i$. Lemma~\ref{cubic} holds for it, with the same proof, since all the sets with at most $3$ labels are admissible. Thus an orthogonal substitution with operator entries, from $X_\varepsilon$ to $X_{\varepsilon'}$, means an orthogonal matrix $u$ with self-adjoint entries satisfying
$$u_{ia}u_{jb}u_{kc}=\varepsilon'(i,j,k)\varepsilon(a,b,c)\,u_{kc}u_{jb}u_{ia}$$
for all the indices. The product of signs is itself a symmetric sign on the pairs $(i,a)$, positive on repetitions. So we can use Section 2 for the entries of $u$.

\begin{samepage}
\begin{thm}\label{vi:signs} An orthogonal substitution with operator entries from $X_\varepsilon$ to $X_{\varepsilon'}$ exists if and only if $q=\tau^*q'$ for some bijection $\tau:I\to I'$. The least matrix size is then
$$\min_\tau 2^{h(\tau)},\qquad 2h(\tau)={\rm rank}\,B_\tau,\qquad (-1)^{(B_\tau)_{ab}}=\varepsilon(a,p,b)\,\varepsilon'(\tau a,\tau p,\tau b)$$
over these bijections, where $p\in I$ is fixed and $a,b\in I-\{p\}$.
\end{thm}
\end{samepage}

\begin{proof} Take an irreducible representation of the algebra generated by the entries. By Lemma~\ref{four}, used on the set of pairs, the squares $u_{ia}^2$ are central, so they are scalars $\lambda_{ia}\ge0$. The matrix $(\lambda_{ia})$ has all row and column sums equal to $1$. Every set of columns has at least as many neighboring rows in the support. Hall's marriage theorem gives a bijection $\tau$ with $\lambda_{\tau(a)a}>0$ for all $a$. The corresponding entries are invertible. Hence their products of $4$ do not vanish, and Lemma~\ref{four} gives $q=\tau^*q'$. The normalized entries are self-adjoint unitaries having the sign
$$\omega_\tau(a,b,c)=\varepsilon(a,b,c)\,\varepsilon'(\tau a,\tau b,\tau c)$$
which is admissible on the whole set $I$. Rescaling by $1/\sqrt N$ and applying Theorem~\ref{sizes} gives a lower bound on every finite representation of these relations, namely $2^{h(\tau)}$. Conversely, given $\tau$, take self-adjoint unitaries $s_a$ of this least size having the sign $\omega_\tau$, and put $u_{ia}=\delta_{i,\tau(a)}s_a$.
\end{proof}

For the half-liberated sphere and its twist both $q$'s are $1$. For any matching the matrix $B_\tau$ has ones off the diagonal and zeros on it. Its kernel is zero in even size and the constant vectors in odd size. The least matrix size is therefore
$$m=2^{[(N-1)/2]}$$
so no scalar substitution connects this pair for $N\ge3$. More generally every two-graph is related to the positive sign, with the size determined by its binary rank.

\begin{samepage}
\begin{thm}\label{vi:group} Assume that $\varepsilon$ has no distinct twins. Then the affine quantum isometry group of $X_\varepsilon$ is given by
$$C(G^+(X_\varepsilon))=\bigoplus_{\sigma\in{\rm Aut}(q)}C^*\big(s_a\mid s_as_bs_c=\omega_\sigma(a,b,c)s_cs_bs_a\big)$$
where the $s_a$ with $a\in I$ are self-adjoint unitaries, and where the entries on the summand $\sigma$ are $u_{ia}=\delta_{i,\sigma(a)}s_a$. The irreducible representations on this summand have dimensions $2^h,2^{h+1}$, where $2h$ is the rank attached to $\omega_\sigma$.
\end{thm}
\end{samepage}

\begin{proof} In an irreducible representation suppose that $\lambda_{ia},\lambda_{ja}>0$ with $i\ne j$. Given $k,l\in I$ choose $c,d$ with $\lambda_{kc},\lambda_{ld}>0$. By Lemma~\ref{four} we have $q(i,j,k,l)=q(a,a,c,d)=1$. Thus $i,j$ are twins, a contradiction. So $(\lambda_{ia})$ is a permutation matrix, of a permutation $\sigma\in{\rm Aut}(q)$. The elements $u_{ia}^2$ are therefore central projections, and $p_\sigma=\prod_au_{\sigma(a)a}^2$ are central projections with sum $1$. On the summand $p_\sigma$ we have the indicated generators and relations. Conversely these relations define a substitution, as in the previous proof. The assertions on the representations come from Theorems~\ref{fibre} and~\ref{sizes}.
\end{proof}

The coproduct is $\Delta(u_{ia})=\sum_ju_{ij}\otimes u_{ja}$, as before. Since $u_{ij}u_{ik}=0$ for $j\ne k$, the projections $u_{ia}^2$ generate a copy of $C({\rm Aut}(q))$. We obtain an exact sequence of compact quantum groups
$$1\to\widehat{\Gamma_N^*}\to G^+(X_\varepsilon)\to{\rm Aut}(q)\to1$$
with quotient map $\lambda$ onto $C^*(\Gamma_N^*)$ given by the identity summand. Indeed $(\mathrm{id}\otimes\lambda)\Delta$ grades words by the product of their column generators. By Corollary~\ref{zero} this product is trivial precisely when odd and even positions have the same letters with multiplicities. Such words on a summand reduce to $\pm p_\sigma$ by sorting each parity separately. Averaging with the group trace thus gives precisely the span of the $p_\sigma$ as fixed algebra, also on the left by using rows. The kernel of $\lambda$ is generated by the $p_\sigma$ with $\sigma\ne1$.

The summand $\sigma$ has characters precisely when $\omega_\sigma=1$, which means $\sigma\in{\rm Aut}(\varepsilon)$. So the classical version of this quantum group is $\mathbb Z_2^N\rtimes{\rm Aut}(\varepsilon)$. When ${\rm Aut}(q)$ is bigger than ${\rm Aut}(\varepsilon)$ this extension cannot split as in Corollary~\ref{zero}, since some permutations have no scalar lift.

Now allow distinct twins and write $I_\alpha$ for their classes. By the cocycle formula $q$ depends only on the classes of its $4$ arguments, so all the permutations inside the classes belong to ${\rm Aut}(q)$.

\begin{samepage}
\begin{thm}\label{vi:twins} For an arbitrary sign $\varepsilon$ the algebra $C(G^+(X_\varepsilon))$ is a direct sum indexed by the permutations $\beta$ of the classes of twins which come from ${\rm Aut}(q)$. On the summand $\beta$ we have $u_{ia}=0$ unless the class of $i$ is the image of the class of $a$, and the blocks between corresponding classes are arbitrary orthogonal matrices, subject to the relations
$$u_{ia}u_{jb}u_{kc}=\varepsilon(i,j,k)\varepsilon(a,b,c)\,u_{kc}u_{jb}u_{ia}$$
also for entries in different blocks.
\end{thm}
\end{samepage}

\begin{proof} If $\lambda_{ia}\lambda_{jb}>0$, then $i,j$ are twins exactly when $a,b$ are. Indeed for any $k,l$ choose $c,d$ as above. We have $q(i,j,k,l)=q(a,b,c,d)$, and can also start with $c,d$ and choose $k,l$. Hence the support matches entire classes. Summing over each matched block gives equal class sizes, and the matching of Theorem~\ref{vi:signs} induces $\beta$. The sums of $u_{ia}^2$ over a row class for fixed $a$ are central projections depending only on the class of $a$. Their products give the required summands. Every $\beta$ occurs by the same theorem and every such block matrix satisfies the substitution equations.
\end{proof}

For $X_A$ the classes are those modulo the radical. Lemma~\ref{trace} recovers the sign from $q$, giving Theorem~\ref{quantum} and Corollary~\ref{zero}. For the positive and the twisted signs all labels are twins, giving $O_N^*$ and $\bar O_N^*$ respectively.

For the Chein loop of $S_3$ on $11$ nonidentity labels, \texttt{signs.py} finds one pair of twins, the elements of order $3$, and $9$ singletons. Both automorphism groups have order $216$. The kernel on classes interchanges the twins, so there are $108$ summands with one block of size $2$.

\medskip
\noindent\textit{Adding the unit.} Keep the label $0$ and let $Y_A$ have coordinates $x_a$ for all $a\in V$, with signs $(-1)^{A(a,b,c)}$. Every translation preserves $q$ since it depends only on differences. Taking one argument equal to $0$ shows that translation by $t$ preserves the signs exactly when $t$ belongs to the radical.

\begin{samepage}
\begin{thm}\label{vi:unit} Let $A$ have zero radical on $V=\mathbb F_2^n$, $n\ge3$. Then
$$1\to\widehat{\Gamma_{2^n}^*}\to G^+(Y_A)\to V\rtimes{\rm Stab}_{GL(V)}(A)\to1$$
and the summand of the map $a\to\sigma(a)+t$ has irreducible representations of dimensions $2^h,2^{h+1}$, with $2h={\rm rank}\,A(t,\cdot,\cdot)$. In particular the translations by $t\ne0$ have no classical points.
\end{thm}
\end{samepage}

\begin{proof} If $A(a+b,a+c,a+d)=0$ for all $c,d\in V$ then $a+b$ is in the radical. So there are no distinct twins. Let $\rho$ be a permutation of $V$ preserving $q$. After composing it with a translation we can assume $\rho(0)=0$. By taking $d=0$ we have $q(a,b,c,0)=(-1)^{A(a,b,c)}$, so $\rho$ preserves $A$. By the observation before Theorem~\ref{congruence} it is linear. For $\rho(a)=\sigma(a)+t$ we get, by expanding,
$$A(a,b,c)+A(\rho a,\rho b,\rho c)=A(t,\sigma(a+b),\sigma(a+c))$$
so the matrix of the sign $\omega_\rho$ with respect to a label $p$ has entries $A(t,\sigma(p+a),\sigma(p+b))$. Since $a\to\sigma(p+a)$ maps $V-\{p\}$ onto $V-\{0\}$, its rank is that of $A(t,\cdot,\cdot)$. This is nonzero for $t\ne0$, because the radical is zero.
\end{proof}

We can also compare different forms, allowing arbitrary radicals.

\begin{samepage}
\begin{cor}\label{vi:same} Let $A,A'$ be alternating trilinear forms on $V=\mathbb F_2^n$, $n\ge3$. An orthogonal substitution with operator entries from $Y_A$ to $Y_{A'}$ exists if and only if $A,A'$ are equivalent, and its least size is then $1$. However, for a given sphere $Y_A$ the least size with the prescribed permutation $a\to a+t$ is
$$2^h,\qquad 2h={\rm rank}\,A(t,\cdot,\cdot)$$
and so the sizes $2^h$ record the ranks of the contractions of $A$.
\end{cor}
\end{samepage}

\begin{proof} Theorem~\ref{vi:signs} gives a bijection preserving the $4$-sign products. Compose with a translation to fix $0$. Taking the last label equal to $0$ recovers the form. The bijection identifies equal contractions and therefore descends to the radical quotients, where it is linear by Section 5. The radicals have equal size, so this lifts to a linear equivalence. Conversely any such equivalence gives a scalar substitution. For the prescribed translation use the rank computation of Theorem~\ref{vi:unit}, valid also for a form with radical, and apply the construction of Theorem~\ref{vi:signs} with this fixed permutation.
\end{proof}

For $Y_{\det}$ the translated support criterion gives the $14$ affine planes in $\mathbb F_2^3$. The $7$ containing $0$ give $S_{\mathbb R,*}^3$, the other $7$ give $\bar S_{\mathbb R,*}^3$. Only quantum symmetries can exchange the types. The permutation group
$${\rm Aut}(q)=\mathbb F_2^3\rtimes GL(3,2)=AGL(3,2)$$
acts transitively on the planes. Of the $1344$ summands, $168$ have irreducible sizes $1,2$ and the other $1176$ have sizes $2,4$.

The translations can be written down with Pauli matrices. Fix $t\ne0$, identify $\mathbb F_2^3/\langle t\rangle$ with $\mathbb F_2^2$, and let $\Gamma_{[a]}$ be the $4$ matrices $1,X,\mathrm iXZ,Z$, labeled by the class $[a]$ of $a$, with $1$ for the class of $0$. Then
$$x_a\to\Gamma_{[a]}\otimes x_{a+t}$$
is a quantum symmetry of $Y_{\det}$ with coefficients in $M_2(\mathbb C)$. Indeed we have
$$\Gamma_{[a]}\Gamma_{[b]}\Gamma_{[c]}=(-1)^{\det(t,a+b,a+c)}\Gamma_{[c]}\Gamma_{[b]}\Gamma_{[a]}$$
by multiplying the commutation signs of the $3$ pairs. Of the $7$ linear planes, $3$ contain $t$ and stay fixed. The other $4$ are exchanged with their complements.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \shift/\side in {0/0,6.2/1}{
 \begin{scope}[xshift=\shift cm]
 \coordinate (0) at (0,0); \coordinate (1) at (1.9,0); \coordinate (2) at (.8,.75); \coordinate (3) at (2.7,.75);
 \coordinate (4) at (0,1.8); \coordinate (5) at (1.9,1.8); \coordinate (6) at (.8,2.55); \coordinate (7) at (2.7,2.55);
 \ifnum\side=0 \fill[plane!18] (0)--(1)--(3)--(2)--cycle; \else \fill[capset!18] (4)--(5)--(7)--(6)--cycle; \fi
 \draw[gray!70] (0)--(1)--(3)--(2)--cycle (4)--(5)--(7)--(6)--cycle (0)--(4) (1)--(5) (2)--(6) (3)--(7);
 \foreach \k in {0,1,2,3}{\ifnum\side=0 \node[circle,fill=plane,text=white,inner sep=0pt,minimum size=14pt] at (\k) {$\k$}; \else \node[circle,fill=white,draw=gray!70,inner sep=0pt,minimum size=14pt] at (\k) {$\k$}; \fi}
 \foreach \k in {4,5,6,7}{\ifnum\side=1 \node[circle,fill=capset,text=white,inner sep=0pt,minimum size=14pt] at (\k) {$\k$}; \else \node[circle,fill=white,draw=gray!70,inner sep=0pt,minimum size=14pt] at (\k) {$\k$}; \fi}
 \end{scope}}
 \draw[->,thick] (3.5,1.3)--(5.5,1.3); \node at (4.5,1.6) {$a\to a+4$};
 \node[plane] at (1.35,-.6) {$S_{\mathbb R,*}^3$}; \node[capset] at (7.55,-.6) {$\bar S_{\mathbb R,*}^3$};
\end{tikzpicture}
\par\smallskip
{\footnotesize The labels of $Y_{\det}$ as vertices of a cube, in binary. A translation exchanges a half-liberated section and a twisted one.}
\end{minipage}\end{center}

Without distinct twins the action on the space of radii is classical. Indeed we have $u_{ia}u_{ja}=0$ for $i\ne j$, and the coaction gives
$$x_a^2\to\sum_iu_{ia}^2\otimes x_i^2$$
where the projections $u_{ia}^2$ generate $C({\rm Aut}(q))$. So $G^+(X_\varepsilon)$ acts on $|K_\varepsilon|$ via the finite group ${\rm Aut}(q)$. For $Y_{\det}$ the complex $K_\varepsilon$ consists of the sets with at most $3$ elements and of the $14$ planes. Every triangle is in exactly one of these planes, and the proof of Theorem~\ref{vi:radii} gives now a wedge of $\binom73-14=21$ spheres $S^2$.

The real points of $Y_A$ form the suspension of those of $X_A$, because the label $0$ can be added to each isotropic subspace.

\medskip
\noindent\textit{The main character.} Put $\chi=\sum_a u_{aa}$. For a permutation of labels the ordinary character counts fixed points. With twins, each fixed class contributes a random matrix trace.

\begin{samepage}
\begin{thm}\label{vi:haar} Let $H$ be the group induced by $\operatorname{Aut}(q)$ on the classes $I_\alpha$ of twins. For independent Haar unitary matrices $Z_\alpha$ of sizes $\# I_\alpha$ we have
$$\int\chi^{2k+1}=0,\qquad
\int\chi^{2k}=\frac1{\#H}\sum_{\beta\in H}E\left|\sum_{\beta\alpha=\alpha}\operatorname{Tr}Z_\alpha\right|^{2k}$$
for $k\ge1$, with the first equality also valid at $k=0$. Without distinct twins the inner sum is a planar random walk with one uniform unit step for each fixed label.
\end{thm}
\end{samepage}

\begin{proof} On the summand $\beta$ let $z$ run through the unitary matrices with blocks from $I_\alpha$ to $I_{\beta\alpha}$. Choose an allowed position $(d,p)$. Take matrix involutions $L_i,R_a$ as in Section 2, self-adjoint with commutation signs $\varepsilon(i,d,j)$ and $\varepsilon(a,p,b)$ respectively. Put
$$D_{ia}=L_i\otimes R_a,\qquad
u_{ia}\to D_{ia}\otimes\begin{pmatrix}0&z_{ia}\\ \bar z_{ia}&0\end{pmatrix}$$
for the allowed positions, with zeros elsewhere. Orthogonality follows by summing along a row or column. Reversing $3$ left factors introduces $\varepsilon(i,j,k)q(i,j,k,d)$, and similarly on the right. The $2$ factors involving $q$ cancel because $\beta$ preserves $q$ on the classes.

This model is faithful. First omit the $D$ factors and consider the universal orthogonal blocks with ordinary half-commutation. Their even algebra is commutative. Write $v_x$ for the entries of these blocks. At a character of the even algebra the matrix of values of $v_xv_y$ is positive of rank one. Indeed $v_xv_yv_zv_w=v_zv_yv_xv_w$ kills all its $2$ by $2$ minors, and the sum of its diagonal is $N$. Its entries are therefore $z_x\bar z_y$ with $z$ block unitary by orthogonality. This proves faithfulness on the even part, hence on the entire algebra by the grading $v\to-v$.

Now tensor any solution entry by entry with $\bar D_{ia}$. This cancels the signs and gives ordinary half-commutation, still with orthogonal blocks. Tensoring back with $D_{ia}$ gives a representation of the model just displayed, by faithfulness in the ordinary case. The common fixed vector $\sum_j e_j\otimes e_j$ of $D_{ia}\otimes\bar D_{ia}$ recovers the original solution on its line tensored with the representation space.

Let $h_\beta$ be normalized matrix trace in the model averaged over independent Haar blocks. Odd words vanish. In an even word both the row list and the column list must be balanced, meaning equal multiplicities in odd and even positions, by invariance under row and column phases. For balanced lists each of the $2$ involution products is a sign. Their product is independent of the pivot. Use the same permutations of odd and even positions on both lists to group the letters into consecutive blocks by column class. This is possible by balance. Each adjacent swap within a parity uses the original triple sign of the entries. Within a block we can then sort each list separately to cancel identical neighbors. All the left labels there are twins, so the extra $q(i,j,k,d)$ is $1$ for every pivot, and likewise on the right.

Project the coproduct to summands $\pi,\rho$ with $\pi\rho=\beta$, writing $\Delta_{\pi,\rho}$ for the resulting map on the summand $\beta$. We claim
$$(\mathrm{id}\otimes h_\rho)\Delta_{\pi,\rho}(w)=h_\beta(w)1,\qquad
(h_\pi\otimes\mathrm{id})\Delta_{\pi,\rho}(w)=h_\beta(w)1$$
for every word $w$. Use compatible pivots $(d,b),(b,p)$ and the same middle matrices. For odd length both sides vanish. Otherwise evaluate the first leg at $z$ and integrate the second at $z'$. Only balanced middle lists survive, so their $2$ involution products are identical signs and cancel. The remaining scalar sums integrate alternating products of entries and conjugates of $zz'$. This matrix has independent Haar blocks of pattern $\beta$. The $2$ diagonal integrals agree by conjugation invariance. The exterior lists must therefore balance too, giving precisely $h_\beta$ times the identity. The reverse integration works in the same way. Since the summand projections have the group coproduct, averaging the $h_\beta$ uniformly gives Haar integration.

On diagonal words the $2$ exterior lists coincide. The triple signs cancel, so every balanced product of the $D_{aa}$ is $1$. Summing the scalar terms gives the asserted formula.
\end{proof}

With one class the formula gives $E|\operatorname{Tr}Z|^{2k}$ for $Z$ Haar on $U_N$. At the other extreme, a permutation with $f$ fixed labels contributes
$$E|z_1+\ldots+z_f|^{2k}=\sum_{k_1+\ldots+k_f=k}\left(\frac{k!}{k_1!\ldots k_f!}\right)^2$$
when the classes are singletons. Indeed integration of the independent phases keeps equal multiplicities in both expansions. For the octonions this gives the following counts and moments.
$$
\begin{array}{|l|rrrrrr|rrrr|}\hline
\hbox{Fixed points}&0&1&2&3&4&7,8&\int\chi^2&\int\chi^4&\int\chi^6&\int\chi^8\\ \hline
X_{\det},\ GL(3,2)&48&98&0&21&0&1&1&3&22&299\\
Y_{\det},\ AGL(3,2)&525&384&392&0&42&1&1&3&16&155\\ \hline
\end{array}
$$
The second moments show that both fundamental representations are irreducible. The $2$ quantum groups have the same fourth moment, and they are distinguished by the sixth one. The programs \texttt{signs.py} and \texttt{isometries.py} compute the groups, the ranks and the moments.

\section{Polynomial relations}

In the proof of Lemma~\ref{cubic} we needed to know all the relations of degree $3$ in the $C^*$-algebra. One might expect that the same argument would work in every degree, by simply applying the cubic relations successively. There is a small surprise in degree $5$.

Return to a general symmetric sign $\varepsilon$ as in Section 2. Let $\mathcal P$ be the abstract complex unital $*$-algebra on self-adjoint letters, with the sphere relation and the prescribed cubic relations. Write $\mathcal B$ for the image of $\mathcal P$ in $C(X_\varepsilon)$. Call a word forbidden if its set of labels is not admissible.

\begin{samepage}
\begin{thm}\label{quintic} Write $\mathcal J=\ker(\mathcal P\to\mathcal B)$, and let $\mathcal P_{\le4}$ denote filtered degree at most $4$. Then
$$\mathcal J=\langle w:w\text{ forbidden},\ \operatorname{length}(w)=5\rangle,\qquad \mathcal J\cap\mathcal P_{\le4}=\{0\}$$
where the brackets denote the two-sided ideal. If some $4$-set is not admissible, then $\mathcal J\ne0$.
\end{thm}
\end{samepage}

\begin{proof} Every forbidden word vanishes in every irreducible representation, by Theorem~\ref{fibre}. In the other direction, at a fixed length $m$ one can permute the odd positions and the even positions separately, up to sign. Indeed interchanging neighbors within either list amounts to reversing $3$ consecutive letters. Choose one ordered word for each pair of multisets of labels in the $2$ lists.

The words in this list with admissible support are linearly independent in $\mathcal B$. To see this, restrict to an admissible set $S$ and use Proposition~\ref{faithful}. In the first block row the only possibly nonzero block of a word is
$$z_{i_1}\bar z_{i_2}z_{i_3}\bar z_{i_4}\ldots \ \Gamma_{i_1}\Gamma_{i_2}\Gamma_{i_3}\Gamma_{i_4}\ldots$$
where the $z$ factors alternate and both products have length $m$. The scalar monomial determines the $2$ multisets, and the matrix multiplying it is invertible. Homogeneity again gives independence on the unit sphere. Varying $S$ detects every admissible word in the list.

For a polynomial of mixed degrees, the automorphism $x_i\to-x_i$ separates the even and odd parts. Within either part one can reach a single length by inserting $1=\sum_i x_i^2$ repeatedly, without increasing the largest length present. Thus the kernel is spanned by forbidden words, and in degrees at most $4$ they are already zero in $\mathcal P$ by Lemma~\ref{four}.

Choose $4$ occurrences in a forbidden word with $q=-1$. If they are split $2+2$ between the $2$ parities we can move them into $4$ consecutive positions, giving zero in $\mathcal P$. If the split is $3+1$ we can move them into $5$ consecutive positions, the fifth slot being filled by an arbitrary letter of the minority parity. For a $4+0$ split choose a letter $p$ of the other parity. The identity
$$q(a,b,c,d)=q(p,b,c,d)q(a,p,c,d)q(a,b,p,d)q(a,b,c,p)$$
follows by cancellation. One factor is negative, reducing to the $3+1$ case. This proves generation in degree $5$.

Finally take $q(a,b,c,p)=-1$. Choose self-adjoint matrix involutions $\Gamma_i$ for $i=a,b,c$ with commutation signs $\varepsilon_{ipj}$, as in Theorem~\ref{fibre}. Put
$$
J=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad X_p=J,\qquad X_i=\begin{pmatrix}0&\Gamma_i\\0&0\end{pmatrix}
 \quad(i=a,b,c)
$$
in block notation, and set all other $X$'s to zero. Use the involution $Y^\sharp=JY^*J$. The $X$'s are self-adjoint for $\sharp$, and their squares sum to $1$. $2$ consecutive strictly upper triangular blocks multiply to zero. The only sign test left for distinct letters is $X_i J X_j=\varepsilon_{ipj}X_j J X_i$, which holds by construction. This gives a homomorphism of the abstract $*$-algebra. In this representation
$$X_a J X_b J X_c=\begin{pmatrix}0&\Gamma_a\Gamma_b\Gamma_c\\0&0\end{pmatrix}\ne0$$
since the $3$ factors are invertible. Thus $x_a x_p x_b x_p x_c$ is nonzero in $\mathcal P$ and zero in $\mathcal B$. The indefinite involution is essential here.
\end{proof}

There is an exact count for the octonions. We use filtered degree because the sum of squares is $1$.

\begin{samepage}
\begin{prop} For $X_{\det}$ the kernel in filtered degree at most $5$ has dimension $112$. The spaces in $\mathcal B$ spanned by words of exact lengths $0,1,\ldots,5$ have dimensions
$$1,\quad 7,\quad 49,\quad 196,\quad 616,\quad 1358$$
respectively, with each length considered separately.
\end{prop}
\end{samepage}

\begin{proof} A forbidden word of length $5$ which has survived the $2+2$ test has $3$ distinct odd letters $a,b,c$ and an even letter $p$ for which $a+p,b+p,c+p$ form a basis. For a second even letter $q$ the $2+2$ test puts $q+p$ in the span of every pair of these basis vectors. Thus $q=p$. Of the $\binom74$ $4$-sets just $7$ are admissible. Each of the remaining $28$ has $4$ possible choices for $p$. The indefinite model in the proof of Theorem~\ref{quintic} isolates each choice. A different $4$-set has a missing label, and a different repeated letter puts $2$ strictly upper triangular matrices next to one another. We obtain $28\cdot4=112$ independent words.

For a fixed length $m$ the proof of Theorem~\ref{quintic} gives one basis word for each pair of multisets of sizes $\lceil m/2\rceil$ and $[ m/2]$ with admissible union. For a set of $s$ labels the number before requiring full support is
$$H_m(s)=\binom{s+\lceil m/2\rceil-1}{\lceil m/2\rceil} \binom{s+[ m/2]-1}{[ m/2]}$$
For $m>0$ put $H_m(0)=0$. Inclusion-exclusion gives $\sum_{j=0}^s(-1)^{s-j}\binom{s}{j}H_m(j)$ for full support. Multiplying by the respective support counts $7,21,35,7$ of Section 3 and summing gives the displayed dimensions. The empty word accounts for $m=0$.
\end{proof}

The quintic witnesses and their separation are tested in \texttt{quintics.py}.

\medskip
\noindent\textit{Counting words.} The basis in the proof of Theorem~\ref{quintic} gives the growth of the polynomial algebra $\mathcal B$ for an arbitrary sign. Let $f_s$ be the number of admissible sets with $s$ elements, and denote by $d_{k,l}$ the number of pairs of multisets of sizes $k,l$ having admissible union. Thus the words of length $m\ge1$ span a space of dimension $d_{k,l}$ with $k=\lceil m/2\rceil$ and $l=[m/2]$.

\begin{samepage}
\begin{thm}\label{vi:growth} For any sign $\varepsilon$ on a nonempty finite set we have
$$\sum_{k,l\ge0}d_{k,l}\,z^kw^l=1+\sum_{s\ge1}f_s\left(\frac{z+w-zw}{(1-z)(1-w)}\right)^s$$
as formal series. If $r$ is the biggest size of an admissible set, then the words of length $m$ span a space of dimension
$$\frac{f_r}{((r-1)!)^2}\left(\frac m2\right)^{2r-2}+O(m^{2r-3})$$
so that $\mathcal B$ has polynomial growth of degree $2r-2$.
\end{thm}
\end{samepage}

\begin{proof} Fix an admissible set $S$. The pairs of multisets with union exactly $S$ are obtained by choosing for each $i\in S$ the multiplicities $k_i,l_i$, not both zero. They contribute the product over $S$ of
$$\sum_{(k_i,l_i)\ne(0,0)}z^{k_i}w^{l_i}=\frac{1}{(1-z)(1-w)}-1=\frac{z+w-zw}{(1-z)(1-w)}$$
and we sum over $S$. For the second assertion, the pairs with union contained in a set of $s$ elements are $\binom{s+k-1}{k}\binom{s+l-1}{l}$ in number, which is a polynomial in $k,l$ with leading term $(kl)^{s-1}/((s-1)!)^2$. Only the sets with $r$ elements contribute to the leading order.

Inserting the sum of squares shows that words of lengths $m$ and $m-1$ span all polynomials of degree at most $m$. Their spans are independent by parity, giving the asserted growth.
\end{proof}

For the octonions inclusion-exclusion over the $14$ maximal sets gives a closed formula. With $H=H_m$ as above the words of length $m\ge1$ span a space of dimension
$$7H(4)+7H(3)-42H(2)+42H(1)$$
which extends the list $7,49,196,616,1358$ of the previous proposition by $2870,5152,9142$. The growth has degree $6$. In the same way, for the sphere $Y_{\det}$ with $8$ coordinates from Section 6 we get $14H(4)-56H(2)+64H(1)$. For $d$ octonion blocks Corollary~\ref{extreme} gives $r=4^d$, and the degree of growth is $2\cdot4^d-2$. For comparison, the sphere $S_{\mathbb R,*}^{N-1}$ has growth of degree $2N-2$, which is the real dimension of the projective space $P^{N-1}_{\mathbb C}$. In this sense the largest sections determine the dimension of $X_A$. The counts are checked by \texttt{growth.py}.

\section{Planar diagrams}

We return to the $2$ signs with which we started. In one problem a sign exchanges coordinates. In another it compares $2$ bracketings of a product. The bridge between them is a sum over face labels on an ordinary $2$-sphere.

We derive the planar face formula by solving for the central signs. We then evaluate prisms and interpret the resulting sums in terms of coordinate sections of $X_A$.

Let $D$ be a connected trivalent graph drawn on the sphere, with the induced cyclic orders. Write $v_D,e_D,s_D$ for its numbers of vertices, edges and faces. A diagram evaluation can be defined without drawing any tensors. Put a loop element on each end of each edge, using mutual inverses on the $2$ ends. At each vertex require the product of the first $2$ labels to equal the inverse of the third in cyclic order. This is independent of the starting slot, by diassociativity and the inverse law. Let $Z_f(D)$ be the number of such assignments for a binary loop with multiplication exponent $f$ and $\delta f=A$, as in Section 1.

Fix a face $o$. Give it grade $0$ and sum over all grades in $V$ for the other faces, allowing repetitions. With $a_p,b_p,c_p$ the $3$ face grades around $p$, set
$$W_A(D)=\sum_{(x_f)_{f\ne o}\in V^{s_D-1}}\prod_{p}(-1)^{A(a_p,b_p,c_p)}$$
Thus we use the signs of $X_A$, extended by $+1$ whenever a label is zero. Write $M=\#V$.

\begin{samepage}
\begin{prop}\label{planar} For $b=e_D-v_D+1=s_D-1$ the number of assignments is
$$Z_f(D)=2^{b-1}\big(M^b+W_A(D)\big)$$
In particular $W_A(D)$ is independent of the face chosen as origin.
\end{prop}
\end{samepage}

\begin{proof} Grades on edges add to zero at each vertex. They can be written uniquely as sums of the $2$ neighboring face grades with $x_o=0$. Indeed this prescription is injective by dual connectivity, and both spaces have $M^b$ elements. For the edge count one can prescribe the grades off a spanning tree and solve along the tree.

Write $P(u)=f(u,u)$. The $2$ signs at the ends of an edge of grade $u$ differ, in additive binary notation, by $P(u)$. At a vertex of grades $u,v,w$ in cyclic order their sum must be $f(u,v)+P(w)$. Keeping just one sign variable per edge gives the binary incidence matrix, whose rank is $v_D-1$. The only compatibility condition is that the sum of all the vertex requirements plus the edge contributions $P(u)$ be zero. If it is zero there are $2^b$ choices.

Put $u=x+y$, $v=y+z$, $w=z+x$ around a vertex and write $H(x,y)=f(x,x+y)$. Expanding the coboundary gives
$$f(u,v)+P(w)=A(x,y,z)+H(x,y)+H(y,z)+H(z,x)$$
Indeed $\delta f(x,u,v)=A(x,y,z)$ and $f(x,w)+f(z,w)=P(w)$ by $\delta f(x,w,w)=0$. The $2$ incidences of each edge have opposite orientations and $H(x,y)+H(y,x)=P(x+y)$. Thus the total compatibility exponent is exactly $\sum_p A(a_p,b_p,c_p)$. The indicator that this sum is zero is half of $1$ plus half of its sign, giving the result.
\end{proof}

\section{Incidence and planar reconstruction}

A $3$-coordinate section is twisted when its $3$ distinct labels have negative sign. Write $T$ for their number as unordered triples, and $T_a$ for the number containing $a\ne0$. All of them are visible from the real locus in the given coordinates. They are exactly the triples for which the real point with the $3$ equal positive coordinates is missing.

\begin{samepage}
\begin{thm}\label{incidence} For the tetrahedron and odd prisms $\mathcal P_{2j+1}$ we have
$$W_A(K_4)=M^3-12T,\qquad \frac{W_A(\mathcal P_{2j+1})}{M^{2j+1}}=1+\sum_{a\ne0}\left(1-\frac{4T_a}{M^2}\right)^j$$
for $j\ge1$. At fixed $M$, the values on the odd prisms determine, and are determined by, the multiset of the $T_a$ for $a\ne0$.
\end{thm}
\end{samepage}

\begin{proof} In the tetrahedron only the vertex opposite the distinguished face can contribute a negative sign. Each twisted triple occurs in $6$ orders and each negative summand costs $2$ compared to $+1$.

For a fixed $a$ put $r_a=\operatorname{rank}\,A(a,\cdot,\cdot)$ and $K_a(y,z)=(-1)^{A(a,y,z)}$, with indices in all of $V$. Character summation over $z$ gives
$$\sum_{y,z}K_a(y,z)=M^2 2^{-r_a},\qquad T_a=\frac{M^2}{4}(1-2^{-r_a})$$
In the latter equality the other $2$ labels can occur in either order. We include $a=0$ temporarily with $T_0=0$.

For a prism with $m$ sides take one polygonal face to have grade zero and the opposite one to have grade $a$. The rectangular faces give a cyclic string of $m$ variables, so the sum is $\sum_a Tr(K_a^m)$. If $R_a$ is the radical of $A(a,\cdot,\cdot)$, then
$$(K_a^2)(y,z)=M\,{\bf1}_{y+z\in R_a},\qquad K_a^3=M^2 2^{-r_a}K_a$$
The second equality uses constancy of rows on cosets of $R_a$. Since $Tr(K_a)=M$, the prism with $2j+1$ sides gives
$$\frac{W_A(\mathcal P_{2j+1})}{M^{2j+1}} =\sum_{a\in V} (2^{-r_a})^j\qquad (j\geq1)$$
The even prisms give the same data since $Tr(K_a^2)=M^2$ and hence $Tr(K_a^{2j+2})=M^{2j+2}2^{-jr_a}$. The zeroth power sum is $M$. The possible ranks are even and at most $n-1$ for $a\ne0$, so a Vandermonde system on the distinct numbers $4^{-k}$ recovers their multiplicities. Removing the one extra zero label proves the claim.
\end{proof}

For the octonions we get $T=28$, $T_a=12$ for all $7$ labels, and hence
$$W_A(K_4)=512-12\cdot28=176,\qquad Z_f(K_4)=4(512+176)=2752$$
for the signed sum and the full count respectively. For $d$ blocks, independence of the face labels in different factors gives $W_{A_d}(D)=W_{\det}(D)^d$ for every planar $D$. In particular the tetrahedral value is $176^d$.

The rank multiplicities are the coefficients of the radical polynomial used by Hora and Pudl\'ak~\cite{HoraPudlak} in dimension $8$. The following pair shows how the prism values lose information. Write $[ijk]=e_i^*\wedge e_j^*\wedge e_k^*$ on $\mathbb F_2^8$. Consider the $2$ forms
$$
\begin{aligned}
 A  &=[278]+[138]+[246]+[156]+[235],\\
A' &=[378]+[368]+[136]+[468]+[147]+[258]\end{aligned}
$$
For each form the contraction ranks $0,2,4,6$ occur with multiplicities $1,3,76,176$. The $3$ rank-$2$ labels are the nonzero elements of $\langle e_4,e_7\rangle$ for $A$ and of $\langle e_2,e_5\rangle$ for $A'$. These small enumerations can be made by adding, for each $[ijk]$, the bit $x_i$ in positions $jk,kj$ of a zero matrix and doing the same for the $2$ cyclic permutations, then reducing the matrix over $\mathbb F_2$ for the $256$ choices of $x$.

Geometrically the $3$ distinguished axes are those lying in the fewest twisted sections. Take any $2$ of them. For the first sphere no twisted section contains both, whereas for the second there are $128$ such sections. Indeed the pair contractions are
$$A(e_4,e_7,\cdot)=0,\qquad A'(e_2,e_5,\cdot)=e_8^*$$
and changing the basis of either plane preserves its pair contraction. Thus these spheres have the same prism values but are incongruent. The distinction is visible as soon as we count incidences at pairs.

We can now ask what happens when all diagrams are allowed. If $2$ real loci are orthogonally congruent, Theorem~\ref{congruence} gives a linear change of face labels and all planar values agree. This gives the following converse problem.

\begin{samepage}
\begin{question} Can one hear the Moufang sphere? More precisely, for alternating trilinear forms $A,A'$ on $\mathbb F_2^n$, suppose that
$$W_A(D)=W_{A'}(D)$$
for every connected trivalent planar diagram with its spherical cyclic orders. Must the real loci be orthogonally congruent?
\end{question}
\end{samepage}

There is a useful distinction here between the sphere and the multiplication giving its signs. For factors $f,f'$ realizing $A,A'$, put $\mu_f(e_a,e_b)=(-1)^{f(a,b)}e_{a+b}$. By Proposition~\ref{planar} and the planar reconstruction theorem of Part II, \emph{Ribbon graphs and Fourier sectors}, equality of all these sums is equivalent to the existence of a unitary $U$ over a $C^*$-algebra with a faithful tracial state such that
$$\mu_{f'}(U\boxtimes U)=U\mu_f,\qquad (U\boxtimes U)_{ij,ab}=U_{ia}U_{jb}$$
with the factors in this order. The question is whether such an equivalence of multiplications forces linear equivalence of the associators. The substitution theorem for the sphere itself concerns different relations.

The prism argument gives an elementary positive case. If the quotient by the radical has dimension $3$, the multiset of $T_a$ detects this dimension by counting the zero values, including the origin. Every nonzero alternating form in dimension $3$ is the volume form. Thus the quotient forms agree up to a change of basis, and one lifts as in Section 5. In higher dimensions the prism counts forget which twisted sections meet at a given coordinate.

\medskip
\noindent\textit{One diagram for sums of small forms.}
The answer is positive whenever both reduced forms are direct sums of forms of dimension at most $9$, with no bound on the number of summands. We give the $28$-vertex test of Part II together with its finite certificate. In particular it distinguishes the pair above.

Write $q(x)=\#R_x$ and $u(x)=\sum_y q(y)q(x+y)$. Work in the dual triangulation, where vertices carry the face grades. Replace an edge with endpoints $a,b$ by a digon, cone it at $c$ and subdivide one of the resulting triangles at $d$ by joining $d$ to its corners. The $4$ new triangle exponents sum to
$$A(a,b,c)+A(a,b,d)+A(b,c,d)+A(c,a,d)=A(a+b,a+c,a+d)$$
Summing over $c,d$ multiplies the weight by $Mq(a+b)$. For a second insertion cone a fresh digon at $c$ and perform the first insertion on $ac$ and $bc$. The $2$ original triangle exponents cancel, so summing over $c$ gives $M^2u(a+b)$. This adds $10$ triangles.

Start with a tetrahedral sphere labeled $0,x,y,z$. Use the first insertion on the edge $0,x$ and the second on both $0,y$ and $x,y$. The dual diagram $D$ has $4+4+10+10=28$ vertices. Summing the original tetrahedral weight over $z$ gives $M{\bf1}_{y\in R_x}$, whence
$$W_A(D)=M^6 I(A),\qquad I(A)=\sum_x\sum_{y\in R_x}q(x)u(y)u(x+y)$$
The positive rational $J(A)=M^{-15}W_A(D)=M^{-9}I(A)$ multiplies under direct sums by the independent face sums. A zero form contributes $1$, so removing the radical leaves $J$ unchanged.

In dimension $9$ Hora and Pudl\'ak~\cite{HoraPudlak9} give $31$ nonzero degenerate and $317$ nondegenerate classes. With the zero form this gives $1+31+317=349$ classes. Independently, \texttt{burnside.py} counts the orbits by averaging $2^{\dim\ker(\bigwedge^3g-1)}$ over $\mathrm{GL}_9(\mathbb F_2)$, grouping matrices by rational canonical form. This power of $2$ counts the forms fixed by $g$, since transposition preserves rank.

For each of the $349$ supports in \texttt{planar9.py} take the kernels of the $512$ binary contraction matrices to get $R_x$, compute $q,u$ and sum over $x$ and $y\in R_x$. All $349$ values of $I$ are distinct, with
$$\min I=57283594551296,\quad \max I=2^{81},\quad \sum I=2425306826904214637232128$$
over these supports. Since $I$ is invariant under a change of basis, the supports exhaust the classes. Adjoining radical directions to reach dimension $9$ therefore covers every reduced form in the stated range. Equivalence of extensions implies equivalence on the radical quotients.

The binary rank of the list of flattened matrices $A(e_i,-,-)$ gives the reduced dimension. At dimensions $0,3,5,6,7,8,9$ the class counts are respectively $1,1,1,3,6,20,317$. Every decomposable positive class in this range has a $3$-dimensional summand, since $3$ is the minimum and $4$ is absent. Multiplying the normalized value in dimension $3$ by each of the values in dimensions $3,5,6$ identifies precisely $5$ distinct decomposable classes. Remove these and the zero class.

For the remaining $343$ integers $I$ take their odd parts $b_s$. For each index set $a=b_s$ and $c=\prod_{t\ne s}b_t$. While $\gcd(a,c)>1$, divide $a$ by this gcd with $c$ fixed. Delete simultaneously all indices ending with $a>1$. The first round deletes $335$ indices and the second deletes the remaining $8$, as checked by \texttt{sphere\_sums.py}. Each deleted term has an odd prime divisor absent from the other terms still present at the start of its round. Its valuation forces the corresponding exponent in any multiplicative relation among the $J$ values to vanish, since the normalization is a power of $2$. Induction proves multiplicative independence.

Refining a decomposition into indecomposables, the value of $J$ thus determines their multiplicities. The fixed ambient dimension gives the remaining radical dimension. Matching the summands and radical yields a linear equivalence and hence an orthogonal congruence of the real loci.

The small prism and incidence calculations use \texttt{checks.py} and \texttt{paper\_checks.py}. The program \texttt{contractions.py} checks the $349$ values by direct convolution.

\section{Recognizing the maximal spheres}

We first isolate a fact about finite arrangements. Let $M$ denote a nonempty connected Hausdorff second countable manifold without boundary. A manifold point has an open neighborhood homeomorphic to a Euclidean space of unspecified dimension. Write $S(E)$ for the unit sphere of a real subspace $E$.

\begin{samepage}
\begin{lem}\label{ss:manifold}
Take a finite family of real subspaces $E_i$, none contained in another, with $\dim E_i\ge2$ and $\dim E_i-\dim(E_i\cap E_j)\ge2$ for every $i\ne j$. Write $X=\bigcup_i S(E_i)$. Then
$$\{\overline C:C\in\pi_0(X_{\rm man})\}=\{S(E_i):i\}$$
where $X_{\rm man}$ denotes the Euclidean manifold locus and $\pi_0$ its connected components.
\end{lem}
\end{samepage}

\begin{proof}
At a point $x$ of one sphere alone this is locally a manifold. At a multiple point take the fundamental classes modulo $2$ of all incident spheres, mapped to $H_*(X,X-\{x\})$. We claim that these classes are independent in the graded direct sum, giving
$$\sum_q\dim_{\mathbb F_2} H_q(X,X-\{x\})\ge\#\{i:x\in S(E_i)\}$$
with coefficients in $\mathbb F_2$. Indeed, if a nonempty sum in a given degree vanishes locally, exactness represents that global sum by a cycle missing $x$. Its compact support misses a neighborhood of $x$. In this neighborhood choose a point of one of the summand spheres off all others, possible since proper linear intersections are nowhere dense there. The same class has nonzero local image at that point by excision, a contradiction. Euclidean local homology has total dimension one.

It remains to see that the single-incidence part of each sphere is connected. Given $2$ points $x,y$ in it, choose a unit $z\in E_i$ off the spans of each intersection with $x$ or with $y$, and off their $2$ individual lines. All excluded subspaces are proper by the codimension bound. The $2$ short great-circle arcs from $x$ and $y$ to $z$ avoid the intersections. The single-incidence parts are relatively open in the manifold locus, disjoint and dense in their respective spheres. The result follows.
\end{proof}

\begin{samepage}
\begin{cor} For the product with the manifold $M$ we have
$$\{\overline C:C\in\pi_0((X\times M)_{\rm man})\}=\{S(E_i)\times M:i\}$$
with closures taken in $X\times M$.
\end{cor}
\end{samepage}

\begin{proof} In a coordinate chart of $M$ the relative product formula and excision give
$$H_q(X\times M,(X\times M)-\{(x,y)\})\simeq H_{q-p}(X,X-\{x\})$$
with coefficients in a field, for $p=\dim M$. Indeed the complement of a point in a product is the union of the $2$ open products obtained by deleting one coordinate point, and the Euclidean local pair has just one generator in degree $p$. Thus a multiple point cannot have Euclidean local homology. A point on a single sphere has a product chart. Connectedness of $M$ gives the assertion. The dimension of any nonempty intersection of these products is intrinsic as well, being the unique degree of nonzero local homology within the intersection.
\end{proof}

\medskip
\noindent\textit{Reconstruction with a manifold factor.} Let $A$ be a scalar alternating $k$-linear form on a finite-dimensional binary space of positive dimension $V$, where $k\ge3$. In $\mathbb R^{V-\{0\}}$ let $X(A)$ consist of the unit vectors whose support contains no list of $k$ labels on which $A$ has value $1$. By multilinearity it is the union of the spheres on the coordinate sets $W-\{0\}$ for maximal subspaces $W$ with $A|_{W^k}=0$. For $k=3$ this is precisely the character space of Section 5.

\begin{samepage}
\begin{thm}\label{stable} Let $A,A'$ be nonzero binary alternating forms of orders $k,k'\ge3$ and take $M,M'$ as above. A homeomorphism gives
$$X(A)\times M\simeq X(A')\times M'\quad\Longrightarrow\quad k=k',\quad\dim M=\dim M',\quad A=\sigma^*A'$$
for some binary linear isomorphism $\sigma$. For fixed $k$ and known $\dim M$ this includes the zero form. In particular Question~\ref{abstractform} has an affirmative answer.
\end{thm}
\end{samepage}

\begin{proof} Write $p=\dim M$. For nonzero $A$ every maximal $W$ has dimension $m\ge k-1$. A proper intersection loses at least $2^{m-1}$ coordinates. Thus the preceding corollary recovers each maximal sphere times $M$. There is more than one such sphere, and some $2$ meet. Indeed every $2$ labels lie in a common maximal subspace since $k\ge3$. If the maximal punctured subspaces were disjoint, a label from each of $2$ distinct ones would contradict this property. In particular there is a nonmanifold point. The zero form gives a manifold, and its dimension $p+2^{\dim V}-2$ gives $\dim V$ when $p$ is known, also for $\dim V=1$.

Choose $2$ distinct products of maximal spheres with $M$ which meet. Subtract the dimension of their intersection from that of the first product. For some $m>l\ge1$ this gives
$$D=(p+2^m-2)-(p+2^l-2)=2^l(2^{m-l}-1)$$
Thus $l$ is the exponent of $2$ in $D$. Subtracting $2^l-2$ from the dimension of the intersection gives $p$. Every nonempty intersection indexed by a nonempty family $J$ now has exactly $b(J)=1+\dim(\bigcap_{j\in J}Y_j)-p$ common labels, with $Y_j$ the recovered products. Set $b(J)=0$ for an empty intersection. The number of labels belonging precisely to $J$ is
$$\sum_{K\supseteq J}(-1)^{\#K-\#J}b(K)$$
Every label occurs. Introducing that many copies of each membership pattern therefore recovers the support complex up to permutation. Its smallest nonface has size $k$, and its faces of size $k$ are exactly the zero $k$-sets.

Adjoin a new zero label and give value zero to lists containing it or a repetition. Write $A_a=A(a,\cdot,\ldots,\cdot)$. We have
$$A_a=A_b\quad\Longleftrightarrow\quad a+b\in R,\qquad A_a+A_b=A_{a+b}$$
where $R$ is the radical. Each class has size $\#R$, and distinct classes give distinct functions with pointwise addition over $\mathbb F_2$. This reconstructs addition on $V/R$ and the induced form. Lifting through arbitrary complements and adjoining a zero summand of dimension $\log_2\#R$ gives the desired equivalence class. A unital $C^*$-isomorphism induces a homeomorphism on the character spaces, so take $M$ to be a point.
\end{proof}

In the trilinear case, maximal isotropics in the radical-free quotient through a nonzero $a$ intersect in its line. For $b\ne 0,a$ write $P,Q$ for the contractions at $a,b$. If $Q$ vanished on all zero pairs of $P$, every $y$ would satisfy $Q(y,-)=0$ or $Q(y,-)=P(y,-)$. $2$ proper kernels cannot cover a vector space. Hence some $y,z$ give $P(y,z)=0$ and $Q(y,z)=1$. A maximal extension of the span of $a,y,z$ excludes $b$. The program \texttt{check\_incidence.py} tests this separation and the incidence data in small dimensions.

The proof reconstructs the form up to equivalence, without claiming that a given homeomorphism is linear. For a zero form the dimension hypothesis on an unknown factor is necessary in general, since $2$ ordinary spheres of positive dimension can be interchanged in their product.

\medskip
\noindent\textit{Homeomorphisms.} The same combinatorics gives information about the symmetries of the real locus, and of the $C^*$-algebra.

\begin{samepage}
\begin{thm}\label{vi:homeo} Let $A$ be an alternating trilinear form with zero radical on $V=\mathbb F_2^n$, and put $N=2^n-1$. There are surjective group homomorphisms
$${\rm Homeo}(X_A(\mathbb R))\to\mathbb Z_2^N\rtimes{\rm Stab}_{GL(V)}(A),\qquad{\rm Aut}(C(X_A))\to\mathbb Z_2^N\rtimes{\rm Stab}_{GL(V)}(A)$$
where an automorphism $\alpha$ acts on characters by $\chi\to\chi\circ\alpha^{-1}$.
\end{thm}
\end{samepage}

\begin{proof} By the manifold locus argument a homeomorphism permutes the maximal spheres, and hence their intersections. For each label $a$, the maximal isotropic subspaces containing $a$ have intersection $\{0,a\}$, by the separation property proved above. So the corresponding spheres meet in the $2$ points $\pm e_a$, and these are precisely the intersections with $2$ points. Thus a homeomorphism permutes the $N$ pairs. The $3$ pairs of $a,b,c$ lie on a common maximal sphere if and only if $A(a,b,c)=0$. Thus the permutation of the labels preserves $A$, and it is linear by the observation in Section 5. Recording what happens inside the pairs gives a signed permutation. All the signed permutations of this form come from automorphisms of $X_A$.
\end{proof}

For the octonions this group has order $2^7\cdot168=21504$. So a topological symmetry of $7$ spheres in $\mathbb R^7$, without any linearity assumption, must respect the Fano plane.

\section{Homotopy and homology}

How much of Theorem~\ref{stable} survives up to homotopy? Write $\simeq$ now for homotopy equivalence. For each isotropic subspace $W$, including $0$, let $\Delta_W$ be the complex of chains of isotropic subspaces strictly above $W$. For iterated suspensions we use $\Sigma^j\emptyset=S^{j-1}$ for $j\ge1$.

\begin{samepage}
\begin{thm}\label{vi:homotopy} Let $A$ be alternating $k$-linear on $V$, with $k\ge3$ and $\dim V\ge2$. Then
$$X(A)\simeq\bigvee_W\Sigma^{2^{\dim W}-1}\Delta_W$$
where $W$ ranges over the isotropic subspaces. Only those containing $R=\operatorname{rad} A$ contribute, since otherwise $\Delta_W$ is contractible.
\end{thm}
\end{samepage}

\begin{proof} Let $K$ be the simplicial complex on $V-\{0\}$ whose faces are the sets with isotropic span. By radial projection $X(A)$ is homeomorphic to the complex having $2$ vertices $\pm a$ over each vertex of $K$, whose faces are the faces of $K$ with a choice of signs. This is an inflation of $K$, in the sense of Bj\"orner, Wachs and Welker~\cite{BWW}. Any $2$ vertices of $K$ are joined by an edge since $k\ge3$, so $K$ is connected, and their theorem gives
$$X(A)\simeq\bigvee_{F\in K}\Sigma^{\#F}{\rm lk}_K(F)$$
over all the faces, including the empty one. On homology this is easy to see. Replace the $2$ basis elements $e_a^+,e_a^-$ over each vertex by $e_a^+$ and $e_a^{-}-e_a^{+}$. The boundary of the second one is zero in the augmented complex, and the chain complex splits according to the set $F$ of vertices where it is used.

Let $W$ be the span of $F$. If there is $b\in W-\{0\}$ outside $F$, then $b$ can be added to any face of the link, which is therefore a cone. So only the faces $F=W-\{0\}$ contribute, and they have $2^{\dim W}-1$ elements. The faces of the corresponding link are the sets $G\subset V-W$ such that $W+{\rm span}(G)$ is isotropic. Send a nonempty face $G$ to this subspace. The inverse image of the lower interval ending at $U$ consists of all nonempty subsets of $U-W$, with maximum $U-W$. Its order complex is contractible. The fiber lemma of Quillen~\cite{Qu} identifies the subdivided link up to homotopy with $\Delta_W$. For a maximal $W$ both complexes are empty.

Finally if $W\not\supseteq R$ then $U\subseteq U+R\supseteq W+R$ are isotropic subspaces strictly containing $W$, for any $U$ in the poset, and this contracts $\Delta_W$.
\end{proof}

Maximal $W$ give the spheres $S^{2^{\dim W}-2}$ of Section 10. The other terms describe their intersections.

\begin{samepage}
\begin{cor}\label{vi:euler} If $N_j$ is the number of isotropic subspaces of dimension $j$, then
$$\chi(X(A))=-2\sum_{j\ge1}(-1)^j2^{j(j-1)/2}N_j$$
for any alternating form of order $\ge3$.
\end{cor}
\end{samepage}

\begin{proof} A face with $s$ elements in $K$ gives $2^s$ faces of dimension $s-1$ in $X(A)$. Group them by their span $W\ne0$. By M\"obius inversion on the lattice of subspaces of $W$ we have
$$\sum_{{\rm span}(F)=W}(-2)^{\#F}=\sum_{U\subseteq W}\mu(U,W)(-1)^{2^{\dim U}-1}=2\mu(0,W)$$
because the summand without $\mu$ is $1$ for $U=0$ and $-1$ for all the other $U$, and $\sum_U\mu(U,W)=0$. With $j=\dim W$ we have $\mu(0,W)=(-1)^j2^{j(j-1)/2}$. The Euler characteristic is minus the sum over $W\ne0$.
\end{proof}

For the octonions we can find the homotopy type by hand.

\begin{samepage}
\begin{thm}\label{vi:fano} The real locus of the octonionic sphere satisfies
$$X_{\det}(\mathbb R)\simeq\bigvee_{7}S^2\ \vee\ \bigvee_{22}S^1$$
up to homotopy. In particular its fundamental group is free on $22$ generators, and its Euler characteristic is $-14$.
\end{thm}
\end{samepage}

\begin{proof} The isotropic subspaces of the determinant are $0$, the $7$ points and the $7$ lines of the Fano plane. Each line gives a sphere $S^2$. For a point, $\Delta_W$ consists of the $3$ lines through it, and $\Sigma$ of $3$ points is $S^1\vee S^1$. This gives $14$ circles. For $W=0$ we get the incidence graph of the Fano plane. It is connected, with $14$ vertices and $21$ edges, and is homotopy equivalent to a wedge of $21-14+1=8$ circles.
\end{proof}

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[scale=.95,every node/.style={font=\small}]
\begin{scope}
\foreach \x/\col in {-1.65/plane,0/urlgreen,1.65/capset}{
 \fill[\col!10,draw=\col!90!black,line width=.65pt] (0,1.2) .. controls ({1.32*\x-.65},.6) and ({1.32*\x-.65},-.6) .. (0,-1.2) .. controls ({1.32*\x+.65},-.6) and ({1.32*\x+.65},.6) .. cycle;
 \draw[\col!80!black] ({.99*\x},0) ellipse (.47 and .14);
 \draw[\col!80!black,densely dashed] (0,1.2) .. controls ({1.32*\x},.6) and ({1.32*\x},-.6) .. (0,-1.2);
}
\fill (0,1.2) circle (1.7pt) node[above] {$e_a$};
\fill (0,-1.2) circle (1.7pt) node[below right] {$-e_a$};
\node at (0,-1.95) {$3$ spheres through $\pm e_a$};
\end{scope}
\begin{scope}[xshift=60mm]
\foreach \k in {0,...,6}{
  \coordinate (p\k) at ({1.35*cos(90+360/7*\k)},{1.35*sin(90+360/7*\k)});
  \coordinate (l\k) at ({1.35*cos(90+360/7*\k+180/7)},{1.35*sin(90+360/7*\k+180/7)});}
\foreach \k in {0,...,6}{
  \pgfmathtruncatemacro{\a}{mod(\k+1,7)}\pgfmathtruncatemacro{\b}{mod(\k+3,7)}
  \draw[gray!80] (l\k)--(p\k) (l\k)--(p\a) (l\k)--(p\b);}
\foreach \k in {0,...,6}{\fill[plane] (p\k) circle (2.2pt); \fill[capset] (l\k) circle (2.2pt);}
\node at (0,-1.95) {incidence graph, $8$ circles};
\end{scope}
\end{tikzpicture}
\par\smallskip
{\footnotesize The $2$ sources of circles. On the left the spheres on the $3$ lines through a point, which meet only at $2$ antipodal points. On the right the points and the lines of the Fano plane.}
\end{minipage}\end{center}

In higher dimension the circles disappear for every trilinear form.

\begin{samepage}
\begin{thm}\label{vi:connected} Let $A$ be any alternating trilinear form on $V=\mathbb F_2^n$. If $n\ge4$ then $X_A(\mathbb R)$ is simply connected. More generally, for $r\ge1$ and
$$n\ge (r+1)(2r+1)+1$$
the real locus is $r$-connected.
\end{thm}
\end{samepage}

\begin{proof} We examine the terms of Theorem~\ref{vi:homotopy}. For $\dim W\ge2$ we have at least $3$ suspensions, so these terms are simply connected, also when $\Delta_W=\emptyset$. For $W=\{0,a\}$ we need $\Delta_W$ to be connected. Let $b,c$ be nonzero in $V/W$, whose dimension is at least $3$. There is a nonzero $d\in V/W$ with $A(a,b,d)=A(a,c,d)=0$, and so the isotropic subspaces spanned by $a,b$ and by $a,c$ are joined by a path through those spanned by $a,b,d$, by $a,d$, and by $a,c,d$. It remains to see that the complex $K$ is simply connected. All pairs of vertices are edges, so every loop is a product of triangles $a,b,c$. If $A(a,b,c)=1$ choose $d\ne0$ with
$$A(a,b,d)=A(b,c,d)=A(a,c,d)=0$$
which is possible since $n\ge4$. We have $d\ne a,b,c$, and the triangle bounds the $3$ faces $abd,bcd,acd$.

For the general bound put $m=2r+2$. Take at most $m$ signed vertices over $s$ distinct labels $a_1,\ldots,a_s$. The possible cone labels form the subspace
$$D=\{d:A(a_i,a_j,d)=0\ \text{for all }i,j\},\qquad \dim D\ge n-\binom s2$$
so $D$ contains a vector different from zero. If $s<m$ the dimension is at least $m$ and we may choose an unused label. For $s=m$ each label carries only one sign, so if the chosen label occurs, take its given sign. Every face on these vertices still spans an isotropic space after adjoining this vertex. Thus every such subcomplex lies in a closed vertex star. Barmak's connectivity theorem in the appendix to Farber~\cite{Farber} gives $r$-connectivity.
\end{proof}

Consider now the action of $\mathbb Z_2^N\rtimes{\rm Stab}(A)$ by signed permutations on $X_A(\mathbb R)$.

\begin{samepage}
\begin{thm}\label{vi:rep} The sign change $(\eta_a)\in\mathbb Z_2^N$ acts on the part of the reduced rational homology of $X_A(\mathbb R)$ coming from the isotropic subspace $W$ as multiplication by
$$\prod_{a\in W-\{0\}}\eta_a$$
so the decomposition of the homology according to $W$ is the one into isotypic components for $\mathbb Z_2^N$. For the octonions the group $\mathbb Z_2^7\rtimes GL(3,2)$ acts irreducibly on $H_2$, of dimension $7$, and $H_1$ is the sum of $2$ irreducible representations, of dimensions $8$ and $14$.
\end{thm}
\end{samepage}

\begin{proof} In the splitting of the chain complex from the proof of Theorem~\ref{vi:homotopy} we can now use over each vertex the basis $\frac12(e_a^++e_a^-)$ and $e_a^{-}-e_a^{+}$. The sign change at $a$ fixes the first element and multiplies the second one by $-1$. So it acts by $-1$ on the components with $a\in F$, and trivially on the others. For $F=W-\{0\}$ this is the formula in the statement. The $W$-components have distinct characters, and they are permuted by ${\rm Stab}(A)$.

For the octonions the $7$ lines are permuted transitively, and $H_2$ has one dimension for each of them. This gives the first assertion. The components of the $7$ points in $H_1$ have dimension $2$, and are also permuted transitively. The stabilizer of a point acts on the component via the permutations of the $3$ lines through it. All the $6$ permutations appear, and this representation of $S_3$ is irreducible. This gives the part of dimension $14$. For $W=0$ we get the $8$-dimensional cycle space of the incidence graph. Its character at $g$ is $1-p(g)-l(g)+f(g)$, counting fixed points, lines and flags respectively, by the graph chain complex. For elements of orders $1,2,3,4,7$ these values are $8,0,-1,0,1$. Indeed the fixed vertices are the invariant subspaces of dimensions $1,2$ and the fixed flags are the incident pairs among them. Enumerating ordered bases gives respective multiplicities $1,21,56,42,48$. The sum of squared values is $64+56+48=168$, proving irreducibility.
\end{proof}

The program \texttt{representation.py} checks that the squared character norms on $H_1,H_2$ are $2,1$ over the $21504$ signed symmetries.

\medskip
\noindent\textit{Computing the homology.} Filter $\Delta_W$ by adjoining subspaces $U$ in order of $j=\dim(U/W)$. Each $U$ cones off the open interval $(W,U)$. Its reduced homology is concentrated in degree $j-2$, of rank $2^{j(j-1)/2}$. Indeed, in the proper part of the lattice of a $j$-space delete the $2^{j-1}$ lines outside a fixed hyperplane $H$. What remains contracts by $P\to P\cap H\subset H$. Restoring those incomparable lines attaches cones on the proper parts for dimension $j-1$. Start with the empty complex at $j=1$.

Thus the relative groups at step $j$ occur only in degree $j-1$, giving a cellular chain complex with one summand per $U$. Start with the augmentation and send each point to $1$. For larger $j$ the boundary from the summand at $U$ identifies it with the kernel of the preceding boundary restricted to the hyperplanes of $U$ above $W$. Indeed restricting throughout to subspaces inside $U$ gives a cone, hence an exact augmented complex. This gives a recursion by binary elimination in \texttt{homotopy.py}. The programs \texttt{classes.py} and \texttt{radicals.py} compute the lists through dimension $7$, with \texttt{direct\_homology.py} checking small cases directly. Here are the polynomials $\sum_i\dim\widetilde H_i(X(A);\mathbb F_2)z^i$ for zero radical, listing the triples $ijk$ of each form as in Section 9.

$$
\begin{array}{|c|l|l|}\hline
n&\hbox{Form}&\hbox{Reduced homology of }X(A)\\ \hline
3&123&22z+7z^2\\
5&123,345&752z^2+300z^3+60z^6+z^{14}\\
6&123,456&3696z^2+1464z^3+308z^4+168z^6+196z^7+49z^{14}\\
6&123,245,346&5632z^2+1792z^3+56z^4+256z^6+90z^7+35z^{14}\\
6&124,134,136,256,345&7856z^2+2604z^3+360z^6+21z^{14}\\
7&123,347,356&97792z^3+42336z^4+11160z^7+1080z^{14}+z^{62}\\
7&156,234,367&26880z^3+14960z^4+5100z^7+16z^8+636z^{14}+28z^{15}+13z^{30}\\
7&124,235,267,347&3584z^3+6496z^4+3480z^7+8z^8+568z^{14}+14z^{15}+7z^{30}\\
7&145,236,357,467&2560z^2+18688z^3+11968z^4+4712z^7+678z^{14}+3z^{30}\\
7&127,134,156,236,457&8234z^2+13546z^3+8568z^4+3906z^7+651z^{14}\\
7&123,156,234,246,345,367&20480z^2+4864z^3+2128z^4+1860z^7+500z^{14}+z^{30}\\ \hline
\end{array}
$$
The row $123,456$ in dimension $6$ is the sum of $2$ octonion blocks. When the radical has dimension $r$, each term over $W\supseteq R$ has the same poset as for the reduced form, and its suspension has exponent $2^{r+\dim W/R}-1$ instead of $2^{\dim W/R}-1$. So the same computation covers all the forms in dimension at most $7$.

We can go further without computing the differentials. Write $b_i$ for the reduced Betti numbers over a fixed field and $m_j$ for the number of maximal isotropic subspaces of dimension $j$.

\begin{samepage}
\begin{thm}\label{vi:betti} For alternating trilinear forms on $\mathbb F_2^n$ with $n\le8$, the Betti numbers of the real locus over any field determine the linear equivalence class. At $n=8$ just
$$(b_{14},b_{30},b_{126})=(m_4,m_5,m_7)$$
distinguishes all $32$ classes, including the zero form.
\end{thm}
\end{samepage}

\begin{proof} For $4\le j\le n\le9$ we claim $b_{2^j-2}=m_j$. A term for $\dim W=i$ in Theorem~\ref{vi:homotopy} can contribute only in degrees
$$2^i-2\le d\le 2^i+n-i-2$$
by the maximum length of a chain above $W$. For $i<j$ the upper bound is at most $2^{j-1}+n-j-1<2^j-2$. For $i>j$ the lower bound is too large. For $i=j$ the desired degree comes from reduced degree $-1$ of $\Delta_W$, giving one generator exactly when $W$ is maximal.

To count, build a reduced echelon basis in increasing order of its highest pivots, with zeros at previous pivots. Extend a basis of $W$ only by vectors in
$$D_W=\{x:A(W,W,x)=0\}$$
and count $W$ as maximal exactly when $D_W=W$. Indeed $W+\langle x\rangle$ is isotropic exactly when $x\in D_W$. Every isotropic space occurs once by uniqueness of the reduced basis. Every maximal one contains the radical, so adjoining radical directions shifts all maximal dimensions by their number. On the representatives of \texttt{classes.py}, the program \texttt{maximal.py} gives
$$
\begin{array}{|c|ccccc|}\hline
 n&4&5&6&7&8\\ \hline
 \#\{(m_4,\ldots,m_n)\}&2&3&6&12&32\\ \hline
\end{array}
$$
in agreement with the complete counts of Section 9. At $n=8$ keeping only $m_4,m_5,m_7$ still gives $32$ values. Below dimension $3$ there is only the zero form. At $n=3$ compare the ordinary $6$-sphere with Theorem~\ref{vi:fano}.
\end{proof}

At $n=7$ the zero form and $2$ reduced forms give $\chi=2$. The pair of Section 9 at $n=8$ even has the same numbers of isotropic spaces in all dimensions. The programs \texttt{euler.py} and \texttt{maximal.py} give
$$(N_1,\ldots,N_6)=(255,10795,49027,14291,243,1),\qquad \chi=-655358$$
in both cases. Yet the numbers of maximal $4$-spaces are $8704$ and $8640$ respectively. Thus $b_{14}$ distinguishes the spheres where every prism fails.

In fact this triple is the unique smallest choice among the $5$ degrees $2^j-2$, $4\le j\le8$. The preceding pair agrees on $(m_5,m_6,m_7,m_8)=(180,1,0,0)$, so we must take $m_4$. Consider now these forms on $8$ coordinates, all with $m_4=0$.
$$
\begin{array}{|l|rrrr|}\hline
 \text{Form}&m_5&m_6&m_7&m_8\\ \hline
 0&0&0&0&1\\
 123&0&0&7&0\\
 123,345&0&60&1&0\\
 123,456&168&49&0&0\\
 123,245,346&256&35&0&0\\
 127,134,156,236,457&651&0&0&0\\ \hline
\end{array}
$$
Among pairs of columns only $m_5,m_7$ distinguish these $6$ rows. Thus the reduction from $5$ degrees to $3$ is sharp within this family of degrees.

At $n=9$ the same shortcut reaches a limit. In the notation of the table take
$$
\begin{array}{|l|r|}\hline
\text{Form}& I\\ \hline
146,178,234,258,279,357&1353430102704128\\
134,135,189,236,357,467,569&1394920795406336\\ \hline
\end{array}
$$
with distinct planar integers from Section 9. Both have $(m_4,\ldots,m_9)=(93696,4724,25,0,0,0)$ and identical counts $N_j$. Whether the full homology or the homotopy type determines the form in every dimension remains open.

\section{Computational checks}

The programs are available on the authors' GitHub pages. From the directory containing the programs run \texttt{python3 -B check.py} with Python 3.11 or later and assertions enabled. Only the standard library is needed. Compare the output with \texttt{verified.txt}.

The programs \texttt{checks.py} and \texttt{paper\_checks.py} cover the loop examples, the $127$ nonempty subsets of the Fano plane, the $2825$ subspaces for $2$ blocks, reversal traces, the tetrahedron, prisms with $3,5,7$ sides and the pair in dimension $8$. The program \texttt{radii.py} enumerates the complexes with $7,8$ labels. The programs \texttt{signs.py} and \texttt{isometries.py} check twin classes, permutations, ranks, translations and character moments through order $8$. The program \texttt{quintics.py} checks the $112$ witnesses and their separation. The word counts in \texttt{growth.py} go through length $8$ for $7$ labels and length $6$ for $8$ labels.

For Section 9 the program \texttt{burnside.py} gives the orbit counts through dimension $9$. The program \texttt{planar9.py} computes $u=M^{-1}H((Hq)^2)$ by character orthogonality, with $H$ the binary Walsh transform and pointwise square. The program \texttt{sphere\_sums.py} checks dimensions, products and divisor rounds. The independent computation in \texttt{contractions.py} compares the $349$ integers and identifies the $32$ classes in dimension $8$.

The independent script \texttt{check\_incidence.py} enumerates all $1044$ binary alternating trilinear forms in dimensions $1$ through $5$. It checks $54150$ maximal isotropic subspaces counted with multiplicity across forms, $33046$ common intersections, $3907645$ quotient triple tests and $407211$ separation tests.

For the real loci, \texttt{homotopy.py}, \texttt{classes.py} and \texttt{radicals.py} compute the binary homology through dimension $7$, and \texttt{direct\_homology.py} compares $2$ cases with simplicial homology. The program \texttt{representation.py} checks the action on homology for the octonions. The programs \texttt{euler.py} and \texttt{maximal.py} count isotropic and maximal isotropic spaces, including the $2$ pairs in dimensions $8,9$. The full homology in dimension $9$ is not used.

\begingroup
\small\raggedright

\endgroup

\medskip
\noindent
\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}